\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[titles]{tocloft}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage{graphicx}
\usepackage{xcolor}
\definecolor{citewarm}{HTML}{B5403B}
\definecolor{refcool}{HTML}{2C5AA0}
\definecolor{easy}{HTML}{1B9E77}
\definecolor{open}{HTML}{9A9A9A}
\definecolor{hard}{HTML}{D95F02}
\usepackage{tikz}
\usetikzlibrary{positioning,decorations.pathreplacing,calc,patterns}
\usepackage[colorlinks=true,linkcolor=refcool,citecolor=citewarm,urlcolor=refcool]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\usepackage{environ}

\setlist{itemsep=1pt,parsep=0pt,topsep=3pt,partopsep=0pt}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{fact}[theorem]{Imported Theorem}
\newtheorem{headline}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\newtheorem{problem}{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{fact}{Imported Theorem}{Imported Theorems}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{problem}{Open Problem}{Open Problems}
\crefname{claim}{Claim}{Claims}
\crefname{headline}{Theorem}{Theorems}
\crefname{figure}{Figure}{Figures}

\makeatletter
\theoremstyle{plain}
\newcommand{\rst@thename}{}
\newtheorem*{rst@plain}{\rst@thename}
\def\rst@name@theorem{Theorem}
\def\rst@name@lemma{Lemma}
\def\rst@name@corollary{Corollary}
\def\rst@name@proposition{Proposition}
\def\rst@name@fact{Imported Theorem}
\NewEnviron{restatable}[3][]{%
  \def\rst@tmptitle{#1}%
  \ifx\rst@tmptitle\@empty\begin{#2}\BODY\end{#2}\else\begin{#2}[#1]\BODY\end{#2}\fi
  \expandafter\xdef\csname rst@num@#3\endcsname{\csname the#2\endcsname}%
  \expandafter\global\expandafter\let\csname rst@body@#3\endcsname\BODY
  \expandafter\gdef\csname rst@title@#3\endcsname{#1}%
  \expandafter\xdef\csname rst@env@#3\endcsname{#2}%
  \expandafter\gdef\csname #3\endcsname{\@ifstar{\rst@do{#3}}{\rst@do{#3}}}}
\newcommand{\rst@do}[1]{%
  \begingroup
  \edef\rst@tmpenv{\csname rst@env@#1\endcsname}%
  \edef\rst@thename{\csname rst@name@\rst@tmpenv\endcsname\space\csname rst@num@#1\endcsname}%
  \renewcommand{\label}[2][]{}%
  \expandafter\let\expandafter\rst@b\csname rst@body@#1\endcsname
  \expandafter\let\expandafter\rst@t\csname rst@title@#1\endcsname
  \ifx\rst@t\@empty\begin{rst@plain}\rst@b\end{rst@plain}%
  \else\begin{rst@plain}[\rst@t]\rst@b\end{rst@plain}\fi
  \endgroup}
\makeatother

\newcommand{\pflab}[2]{\ensuremath{\langle#1\rangle}#2}
\newenvironment{steps}{\begin{list}{}{%
    \setlength{\leftmargin}{2.1em}\setlength{\labelwidth}{1.9em}\setlength{\labelsep}{0.2em}%
    \setlength{\itemsep}{2pt}\setlength{\parsep}{1pt}\setlength{\topsep}{2pt}\setlength{\partopsep}{0pt}%
    }}{\end{list}}
\newcommand{\step}[2]{\item[\pflab{#1}{#2}.]}
\newcommand{\qedstep}[2]{\item[\pflab{#1}{#2}.]\textsc{q.e.d.}}
\newcommand{\pf}{\par\textsc{Proof:}\ }
\newcommand{\sref}[2]{\pflab{#1}{#2}}
\newcommand{\Assume}{\textsc{Assume:}\ }
\newcommand{\Prove}{\textsc{Prove:}\ }
\newcommand{\Let}{\textsc{Let:}\ }

\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\poly}{\mathrm{poly}}
\DeclareMathOperator{\polylog}{polylog}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\OV}{\mathsf{OV}}
\newcommand{\DISJ}{\mathsf{DISJ}}
\newcommand{\ATT}{\mathsf{ATT}}
\newcommand{\LDOV}{\mathrm{LDOV}}

\newcommand{\Spread}{W}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title{Fast Attention after SETH:\\ The Exact Exponent and the Hypotheses Behind It}
\hypersetup{pdftitle={Fast Attention after SETH: The Exact Exponent and the Hypotheses Behind It},
  pdfauthor={Xiaoyu Li}}
\author{Xiaoyu Li\thanks{University of New South Wales, \texttt{xiaoyulics@gmail.com}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Alman and Song showed that attention with head dimension $O(\log n)$ can be approximated in almost linear
time when the entries are $o(\sqrt{\log n})$, and needs quadratic time at $\Theta(\sqrt{\log n})$ under the Strong
Exponential Time Hypothesis. In October 2026 the Exponential Time Hypothesis was refuted, and with it SETH. The
quadratic lower bound now rests on the hardness of Orthogonal Vectors in dimension $c\log n$ (LDOV), which no
open hypothesis about satisfiability is known to imply. We measure an instance by its spread $W$, the largest gap
between two logits of a row. At every nontrivial constant precision and in every dimension between $\omega(\log n)$
and $n^{o(1)}$, we show that under LDOV the time exponent of attention is exactly $1+\min\{W/\ln n,1\}$: uniform
sampling of keys is optimal, the cost is $\min\{n\,e^{W},n^2\}$ up to factors $n^{o(1)}$, and the transition to
quadratic time sits at $W=\ln n$, the spread at which one key can outweigh all others. At polynomial precision and in
dimension $O(\log n)$ the threshold becomes $\Theta(\log n)$, with a constant that tends to zero as the precision grows,
and the dimension moves it: at precision $n^{-1-O(1/\log\log n)}$, spread $O(\log n/\log\log n)$ is hard in dimension
$(\log n)^{1+\Omega(1)}$ but easy in dimension $O(\log n)$. From satisfiability we obtain hardness at spread
$(1+\theta)\ln n$ in dimension $n^{o(1)}$, provided the hard CNF formulas have $N^{c_0}$ clauses for some $c_0<2$, and we
show that the construction behind this bound, which builds one instance for each proof of a Merlin--Arthur protocol
for disjointness, needs $c_0<2$ for every such protocol. For the entry bound, every
reduction that embeds Orthogonal Vectors vector by vector, with polynomial blowup and logit gap $\Omega(\log n)$,
yields a Merlin--Arthur protocol for disjointness; by Klauck's lower bound, such reductions cannot derive
$B=\Theta(\sqrt{\log n})$ from Orthogonal Vectors in dimension $(\log n)^{1+\Omega(1)}$. We also map the conditional lower
bounds for attention in the literature to the hypotheses that now support them, and find two families whose
hypotheses are false, one of them in part of its parameter range.
\end{abstract}

\newpage
\setcounter{tocdepth}{2}
{\small\tableofcontents}
\newpage

\section{Introduction}\label{sec:intro}

Attention computes, for each of $n$ queries, an average of $n$ value vectors weighted by the softmax of
the query's inner products with $n$ keys. The standard algorithm takes time $\Theta(n^2d)$. Alman and
Song~\cite{AS23} found that whether one can do better depends on the size of the entries. With head
dimension $d=O(\log n)$ and entries bounded by $B$, attention can be approximated to precision $1/\poly(n)$ in
time $n^{1+o(1)}$ if $B=o(\sqrt{\log n})$, and it needs time $n^{2-o(1)}$ if $B=\Theta(\sqrt{\log n})$, assuming
the Strong Exponential Time Hypothesis (SETH). The threshold has been extended to the gradient used in
training~\cite{AS24grad}, to tensor attention~\cite{AS24tensor}, to large entries in head dimension
$2^{\Theta(\log^*n)}$~\cite{GHSXY25}, to every nontrivial constant precision~\cite{HAPTP26}, and to multi-head and
multi-layer transformers~\cite{SXYY26}, under SETH or hypotheses derived from it, and it underlies lower bounds
for many transformer variants (\cref{sec:ledger}).

In October 2026 two works refuted the Exponential Time Hypothesis~\cite{OAI26,Cla26}. For every constant $k$,
both count the satisfying assignments of a $k$-CNF on $N$ variables in time $2^{N/(\log N)^{1/2-o(1)}}$. SETH
implies ETH, so SETH is false, and the attention bounds lose the hypothesis they were proved from. The lower
bounds themselves are not contradicted: the new algorithms say nothing about Orthogonal Vectors ($\OV$), or its
$k$-party version, the problems these reductions start from. What the refutation removes is the derivation of
the bounds from satisfiability. SETH implied the hardness of $\OV$ in dimension $c\log n$ through the
sparsification lemma, and this route now starts from a false statement, since CNF-SAT with linearly many
clauses is subexponential~\cite[Proposition~6.1]{Li26}. The hardness of $\OV$ in dimension $c\log n$, the
low-dimensional $\OV$ hypothesis (LDOV), is now a hypothesis of its own. The form of SETH that survives,
CNF-SETH, gives through Williams' reduction the hardness of $\OV$ in dimension $(\log n)^{O(1)}$, and no reduction
to dimension $O(\log n)$ is known. The ledger of~\cite[Section~6]{Li26} records that the attention thresholds now
rest on LDOV. Within the same month, the 3SUM and APSP hypotheses were refuted as well~\cite{AVW26}.

This paper determines, under LDOV, the time exponent of attention at constant precision at every spread and in
every dimension between $\omega(\log n)$ and $n^{o(1)}$, and the hypotheses on which each part of the answer rests. The answer is sharper than the original
threshold, and it separates two readings of it that used to be the same.

\subsection{Results}\label{sec:results}

We measure an attention instance by its \emph{spread} $\Spread$: the largest difference between two logits
in the same row. The spread is the normalization-free form of the entry bound: in the normalization of
Alman and Song, $\Spread\le2B^2$. It also has a direct meaning. A row with spread $\Spread$ gives every key at
most $e^{\Spread}/n$ of its weight, so a single key can carry constant weight only when $\Spread\ge\ln n-O(1)$.
Precision is additive, and the values lie in $[-1,1]$.

\begin{headline}[The exponent at constant precision; \cref{cor:sampling,thm:ldovlb,rem:pm,thm:curve,cor:exponent}]\label{thm:A}
Fix a precision $\eps\in(0,1)$ and $\kappa>0$.
\begin{enumerate}[label=(\roman*)]
\item In every dimension $d\le n^{o(1)}$, time $n^{1+\min\{\kappa,1\}+o(1)}$ suffices for attention with spread $\kappa\ln n$:
uniform sampling of keys if $\kappa<1$, direct computation otherwise.
\item Under LDOV, for every $\gamma>0$ there is $C$ such that in dimension $C\log n$, attention with spread
$\kappa\ln n$ needs time $n^{1+\min\{\kappa,1\}-\gamma}$, already for values in $\{-1,1\}$, and for values in $\{0,1\}$ if
$\eps<1/2$.
\end{enumerate}
\end{headline}

So under LDOV, at constant precision and in every dimension between $\omega(\log n)$ and $n^{o(1)}$, the cost of
attention is $n\cdot e^{\Spread}$ up to factors $n^{o(1)}$ until it reaches $n^2$, and uniform sampling is optimal. The
transition to quadratic time sits at $\Spread=\ln n$, the spread at
which one key can first outweigh all others: for every $\theta>0$, spread $(1-\theta)\ln n$ takes time
$n^{2-\theta+o(1)}$, while under LDOV spread $(1+\theta)\ln n$ has no $O(n^{2-\gamma})$ algorithm for any $\gamma>0$,
already in dimension $C_{\gamma,\theta}\log n$ and at every nontrivial constant precision (\cref{thm:ldovlb,rem:pm}); in
dimension $(\log n)^{O(1)}$, spread $\ln n+O(1)$ suffices (\cref{cor:additive}). Alman and Song proved hardness at
precision $1/\poly(n)$, and Haverbeck, Amo Alonso, Posada-Moreno, Trimpe and Pavone~\cite{HAPTP26} at every
nontrivial constant precision, both with an unspecified constant $C'$ in $B=C'\sqrt{\log n}$.

\begin{headline}[Precision and dimension move the threshold; \cref{cor:parity,cor:precision}]\label{thm:B}
Assume LDOV, and let $\gamma\in(0,1)$.
\begin{enumerate}[label=(\roman*)]
\item In dimension $O_\gamma(\log n)$ and at precision $n^{-\beta}$, spread $\kappa\ln n$ can be handled in time
$O(n^{2-\gamma})$ for some $\kappa=\kappa_\gamma(\beta)>0$, while for every $\kappa>0$ it needs more once
$\beta\ge O_\gamma(\log(2+1/\kappa))$. Spread $1$, and even entries bounded by $2$ in the normalization
of~\cite{AS23} (\cref{rem:entries2}), need time $n^{2-\gamma}$ at precision $n^{-O_\gamma(\log\log n)}$.
\item For every $C'>0$, at precision $n^{-1-O_{\gamma,C'}(1/\log\log n)}$, spread $O_{\gamma,C'}(\log n/\log\log n)$ needs
time $n^{2-\gamma}$ in dimension $(\log n)^{1+C'}$, and for every $\delta\in(0,1/2]$, at precision $\Theta_{\gamma,\delta}(1/n)$,
spread $O_{\gamma,\delta}(1)$ needs it in dimension $O_{\gamma,\delta}(n^{\delta})$.
\end{enumerate}
\end{headline}

So the constant $\ln n$ belongs to constant precision. At polynomial precision the threshold is $\Theta(\log n)$
in dimension $O(\log n)$, with a constant that tends to zero as the precision grows, and, unlike at constant
precision, the dimension moves it further: in dimension $O(\log n)$ every spread $o(\log n)$ is easy at every
polynomial precision (\cref{thm:poly}), while under LDOV, in every dimension between $(\log n)^{1+\Omega(1)}$ and
$n^{o(1)}$ and at every precision $n^{-\beta}$ with $\beta>1$, spread $O(\log n/\log\log n)$ is hard (\cref{cor:parity}(b) and padding). The lower
bounds count orthogonal partners modulo $r+1$ through the integer $r^K\sum_b(1+1/r)^{F(a,b)}$, where $F(a,b)$ counts
the blocks of coordinates in which $a$ and $b$ intersect. This generalizes the parity argument of Gupta et
al.~\cite{GHSXY25}, and the blocks trade dimension for precision.

The next two results concern satisfiability. Both depend on the \emph{clause exponent}: CNF-SETH with
exponent $c_0$ asserts that CNF formulas with $N$ variables and $N^{c_0}$ clauses need time $2^{(1-\gamma)N}$ for
every $\gamma>0$. Exponent $1$ is refuted~\cite{Li26}, and every exponent $c_0>1$ is open.

\begin{headline}[What satisfiability supports; \cref{thm:cnfseth,thm:belowtwo,rem:pm}]\label{thm:C}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Under CNF-SETH, for every $\gamma>0$, attention at precision $1/6$ needs time $n^{2-\gamma}$ in dimension
$d=(\log n)^{C_\gamma}$ with spread $d\ln(16n)$. This combines the exact embedding of~\cite[Lemma~5.6]{GHSXY25}
with Williams' reduction.
\item Under CNF-SETH with clause exponent $c_0<2$, for all $\gamma,\theta>0$ and every nontrivial constant precision,
attention with spread $(1+\theta)\ln n$ needs time $n^{2-\gamma}$ in dimension $n^{o(1)}$.
\end{enumerate}
\end{headline}

\begin{headline}[A barrier for the entry bound; \cref{thm:barrier,cor:barrier}]\label{thm:D}
Let a reduction map each vector of an $\OV$ instance in dimension $D$, for each of $2^p$ values of an index, to a
query or key vector, and separate orthogonal from non-orthogonal pairs by a gap $\Delta$ in the logits. Let $\sigma$
be the product of the largest Euclidean norms of the query vectors and of the key vectors; in the normalization
of~\cite{AS23} with entries bounded by $B$, $\sigma\le B^2$. Then $(\sigma/\Delta)^2\log(2+\sigma/\Delta)\ge\Omega(D/(p+1))$. In
particular, for $D=(\log n)^{c_0}$ with $c_0>1$, polynomial blowup and $\Delta=\Omega(\log n)$, such reductions need
$B\ge(\log n)^{(1+c_0)/4-o(1)}$.
\end{headline}

The proof turns such a reduction into a Merlin--Arthur protocol for disjointness, in which Merlin names the copy
and the players estimate the inner product from random-sign projections, and applies Klauck's lower
bound~\cite{Kla03}. Taken together, \cref{thm:C,thm:D} say that the two readings of the threshold come apart.
Measured by the spread, hardness at $(1+\theta)\ln n$ follows, in dimension $n^{o(1)}$, from a hypothesis about
satisfiability with clause exponent below $2$, and the construction behind it, which builds one gap instance for
each proof of a one-message Merlin--Arthur protocol for disjointness (\cref{lem:magap}), needs clause exponent below $2$
for every such protocol (\cref{rem:forced}). Measured by the entry bound, reductions of this kind with polynomial blowup and gap
$\Omega(\log n)$ cannot derive $B=\Theta(\sqrt{\log n})$ from $\OV$ in dimension $(\log n)^{1+\Omega(1)}$; for them, the
entry form of the threshold needs LDOV. \Cref{tab:summary} collects the picture.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}L{3.0cm}L{4.4cm}L{6.7cm}@{}}
\toprule
Regime & Upper bound (unconditional) & Lower bound, for every $\gamma>0$ (time $n^{2-\gamma}$ unless noted)\\
\midrule
constant precision, $C\log n\le d\le n^{o(1)}$ & spread $\kappa\ln n$: time $n^{1+\min\{\kappa,1\}+o(1)}$
(\cref{cor:exponent}) & spread $\kappa\ln n$: time $n^{1+\min\{\kappa,1\}-\gamma}$, LDOV, $d=O(\log n)$
(\cref{cor:exponent}); spread $(1+\theta)\ln n$: LDOV, $d=O(\log n)$ (\cref{thm:ldovlb}), or CNF-SETH$_{c_0}$ with $c_0<2$,
$d=n^{o(1)}$ (\cref{thm:belowtwo}); spread $\ln n+O(1)$: LDOV, $d=(\log n)^{O(1)}$ (\cref{cor:additive}); spread
$d\ln(16n)$ at precision $1/6$: CNF-SETH, $d=(\log n)^{O(1)}$ (\cref{thm:cnfseth})\\
\addlinespace
precision $n^{-\beta}$, $d=O(\log n)$ & spread $\le\kappa\ln n$ with $\kappa=\kappa(C,\beta,\eta)$: $O(n^{1+\eta})$
operations on $O(\log^2n)$-bit rationals (\cref{thm:poly}) & spread $\kappa\ln n$ once $\beta\ge O(\log(2+1/\kappa))$: LDOV
(\cref{cor:precision})\\
\addlinespace
precision about $1/n$, $d\ge(\log n)^{1+\Omega(1)}$ & see the next row (\cref{prop:polyhigh}) & spread
$O(\log n/\log\log n)$ at precision $n^{-1-O(1/\log\log n)}$; spread $O(1)$ at $d=O(n^{\delta})$ and precision
$\Theta(1/n)$: LDOV (\cref{cor:parity})\\
\addlinespace
precision $n^{-\beta}$, $d=(\log n)^{C}$, $C>1$ & spread $\le(\log n)^{1-a}$ for $a\in(4(\beta+5)(C-1)/\eta,1]$:
$O(n^{1+\eta})$ operations (\cref{prop:polyhigh}) & spread $O(\log n/\log\log n)$ for $\beta>1$: LDOV (\cref{cor:parity});
the gap is \cref{prob:dimension}\\
\addlinespace
entry bound $B$, normalization of~\cite{AS23} & $B^2\le(1-\theta)\ln n/2$ at constant precision (\cref{cor:sampling},
since $\Spread\le2B^2$) &
$B^2=O(\log n)$: LDOV (\cref{rem:entries}). Barrier: gap embeddings from $\OV$ in dimension $(\log n)^{c_0}$, $c_0>1$,
with $p=O(\log n)$ and $\Delta=\Omega(\log n)$ need $B^2\ge(\log n)^{(1+c_0)/2-o(1)}$ (\cref{cor:barrier})\\
\bottomrule
\end{tabular}
\caption{Fast attention after the refutation of SETH. The spread is the largest difference of two logits in a
row; $\theta,\kappa,\eta,\delta,\beta,a>0$, $C$, $c_0$ and the exponent in $(\log n)^{1+\Omega(1)}$ are constants, and
the constants in the lower bounds depend on $\gamma$ and on them.}
\label{tab:summary}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=3.0cm]
  \fill[hard!25] (0,1) -- (3.5,1) .. controls (4.5,1) and (5,0.5) .. (6.5,0.3)
       .. controls (7.5,0.2) and (8.5,0.15) .. (9,0.14) -- (9,1.4) -- (0,1.4) -- cycle;
  \fill[easy!30] (0,0) -- (0,1) -- (1.5,0.08) .. controls (3,0.05) and (6,0.03) .. (9,0.02) -- (9,0) -- cycle;
  \fill[open!20] (0,1) -- (1.5,0.08) .. controls (3,0.05) and (6,0.03) .. (9,0.02) -- (9,0.14)
       .. controls (8.5,0.15) and (7.5,0.2) .. (6.5,0.3) .. controls (5,0.5) and (4.5,1) .. (3.5,1) -- cycle;
  \draw[->] (0,0) -- (9.3,0) node[below left,font=\footnotesize] {higher precision $n^{-\beta}$ $\longrightarrow$};
  \draw[->] (0,0) -- (0,1.5) node[above,font=\footnotesize] {spread $W/\ln n$};
  \draw (0,1) -- (-0.08,1) node[left,font=\footnotesize] {$1$};
  \draw (0,0) node[below,font=\footnotesize] {constant};
  \draw (1.5,0) -- (1.5,-0.03) node[below,font=\footnotesize] {$n^{-1/2}$};
  \fill (0,1) circle (1.6pt);
  \node[font=\footnotesize,align=center] at (0.55,0.3) {$n^{2-\Omega(1)}$};
  \node[font=\footnotesize,align=center] at (7.2,0.78) {$n^{2-\gamma}$ under LDOV\\[-1pt](\cref{thm:ldovlb,cor:precision})};
  \node[font=\footnotesize,text=black!70] at (6.9,0.15) {open};
  \draw[<-,thin] (0.06,1.03) -- (0.8,1.22) node[right,font=\footnotesize] {constant precision: sharp at $W=\ln n$ (\cref{thm:A})};
  \draw[<-,thin] (0.75,0.48) -- (2.1,0.55) node[right,font=\footnotesize] {sampling};
  \draw[<-,thin] (3.0,0.045) -- (3.4,0.3) node[above,font=\footnotesize] {polynomial method};
\end{tikzpicture}
\caption{Schematic phase diagram in dimension $O(\log n)$, not to scale; the dimension constant depends on
$\gamma$, and at constant precision also on $\theta$. At constant precision the easy and hard regions meet at spread
$\ln n$, and below it the exponent is $1+W/\ln n$ (\cref{cor:exponent}). At precision $n^{-\beta}$ and spread
$(1-2\beta-\xi)\ln n$, for a constant $\xi>0$, sampling takes time $n^{2-\xi+o(1)}$; beyond $\beta=1/2$ the polynomial
method takes over. At precision
$n^{-\beta}$ both boundaries are $\Theta_\beta(\ln n)$ and tend to $0$ as $\beta$ grows. Under CNF-SETH alone we prove
hardness at spread $d\ln(16n)$ in dimension $d=(\log n)^{O(1)}$ (\cref{thm:cnfseth}).}
\label{fig:phase}
\end{figure}

\subsection{What is new}\label{sec:new}

The ledger of~\cite[Section~6, group~(6)]{Li26} states two facts: the quadratic attention bounds rest on LDOV
after the refutation, and bounds proved for every $d=\omega(\log n)$ hold under CNF-SETH in dimension
$\polylog n$. This paper turns the first statement into a characterization: at constant precision the exponent is
determined at every spread and in every dimension between $\omega(\log n)$ and $n^{o(1)}$, and the constant $\ln n$ of
the threshold is exact (\cref{thm:A}). It makes the second explicit for attention (\cref{thm:C}(i)); under the
stronger hypothesis of clause exponent below $2$ it obtains the lower bound at spread $(1+\theta)\ln n$ in dimension
$n^{o(1)}$ (\cref{thm:C}(ii)), and it shows that its construction, one gap instance for each proof of a
Merlin--Arthur protocol, needs clause exponent below $2$ for every such protocol (\cref{rem:forced}). The dependence on precision and dimension (\cref{thm:B}) and the barrier
(\cref{thm:D}) are new. Relative to the attention literature, \cref{thm:A} locates the threshold exactly in the
spread, at $(1\pm\theta)\ln n$, and gives the exponent below it, where~\cite{AS23,HAPTP26} give hardness at
$B=C'\sqrt{\log n}$ with $C'$ unspecified; in the entry form the constant remains open (\cref{sec:ldov-lb}).
\Cref{thm:B} shows why the threshold of~\cite{AS23} has no single constant at polynomial precision, and that
dimension, which does not affect the exponent at constant precision between $C\log n$ and $n^{o(1)}$, matters there.
\Cref{sec:ledger} maps the conditional lower bounds for attention in the literature, most of them SETH-based, to
the hypotheses that now support them; two families turn out to rest on refuted hypotheses, one of them in part of
its parameter range.

The upper bounds are uniform sampling and the polynomial method of~\cite{AS23}. The lower bounds use the
distributed PCP of Abboud, Rubinstein and Williams~\cite{ARW17} in the efficient form of
Rubinstein~\cite{Rub18}, as packaged by Chen~\cite{Che18}, the counting argument of~\cite{GHSXY25} in a general base
and over blocks, and Williams' reduction~\cite{Wil05}. The barrier uses random-sign projections, Klauck's
rectangle argument~\cite{Kla03} and Razborov's corruption bound~\cite{Raz92}.

\paragraph{Organization.}
\Cref{sec:prelim} defines the problem and states the hypotheses and imported theorems.
\Cref{sec:threshold,sec:precision,sec:sat} prove \cref{thm:A,thm:B}, and \cref{thm:C,thm:D}, with full proofs
in \cref{app:threshold,app:precision,app:sat}, written as structured proofs in the style of Lamport~\cite{Lam95,Lam12}.
\Cref{app:roadmap} is a roadmap of these proofs, and \cref{fig:dependency} there shows how the results depend on each other.
The subsections of the appendices follow those of the body: \cref{app:curve}, for example, holds the proofs for
\cref{sec:curve}.
\Cref{sec:ledger} is the ledger, and \cref{sec:outlook} discusses related work and open problems.

\paragraph{AI disclosure.}
This paper was written with Claude Opus~5.5 (Anthropic), working as an agent in Claude Code. The author
posed the question and directed the presentation. Claude chose the results, proved them, wrote the text and drew the figures.
Separate Claude agents searched the literature, audited the proofs and reviewed the paper as referees, and
the paper was revised to address their findings. At the author's request, ChatGPT (OpenAI) then reviewed the
proofs and the tables of prior results and found no fatal or major problems; Claude checked each of its minor
findings against the proofs and the cited sources, and corrected the text without changing any proof. The gadgets, the counting identities and the reductions
for the precision bounds were tested on small random instances, the identities in exact arithmetic. The author
is responsible for the content.

\section{Preliminaries}\label{sec:prelim}

We write $\log$ for $\log_2$, $\ln$ for the natural logarithm, and $[n]=\{1,\dots,n\}$. For
$a,b\in\{0,1\}^D$ the inner product $\ip ab$ counts common ones; $a$ and $b$ are \emph{orthogonal} if
$\ip ab=0$.

\subsection{Attention and its parameters}\label{sec:attention}

\begin{definition}[Attention]\label[definition]{def:attention}
An \emph{attention instance} consists of queries $q_1,\dots,q_{n}\in\R^d$, keys $k_1,\dots,k_{n'}\in\R^d$
and values $v_1,\dots,v_{n'}\in[-1,1]^{d_v}$. The \emph{logits} are $\ell_{ij}=\ip{q_i}{k_j}$, the
\emph{attention weights} are $\pi_{ij}=e^{\ell_{ij}}/\sum_{j'}e^{\ell_{ij'}}$, and the \emph{output} of
query $i$ is $o_i=\sum_j\pi_{ij}v_j\in[-1,1]^{d_v}$. The \emph{spread} of row $i$ is
$\max_j\ell_{ij}-\min_j\ell_{ij}$, and the spread $\Spread$ of the instance is the largest spread of a
row.
\end{definition}

Matrix notation writes the output as $D^{-1}AV$ with $A=\exp(QK^\top)$ and $D=\mathrm{diag}(A\ind)$.
Every normalization used in the literature is a rescaling of the queries. Alman and Song~\cite{AS23} use
$A=\exp(QK^\top/d)$ with all entries of $Q,K$ in $[-B,B]$, so every logit lies in $[-B^2,B^2]$ and
$\Spread\le2B^2$. Gupta, Huang, Saha, Xu and Ye~\cite{GHSXY25} use $A=\exp(QK^\top)$ with entries in
$[-B,B]$, so $\Spread\le 2dB^2$. Transformers use $A=\exp(QK^\top/\sqrt d)$. We state all results for the
spread of the logits that enter the softmax. It does not depend on how a normalization is split between the
queries, the keys and a factor such as $1/d$, and it is invariant under adding a constant to all logits of a
row.

\begin{definition}[Approximate attention]\label[definition]{def:att}
$\ATT(n,d,\Spread,\eps)$ is the following problem. The input is an attention instance with $n$ queries,
$n$ keys, dimension $d$, $d_v\le d$ value coordinates, and spread at most $\Spread$. The goal is to
output vectors $\tilde o_i$ with $\|\tilde o_i-o_i\|_\infty\le\eps$ for all $i$. A randomized algorithm
solves it if it succeeds with probability at least $2/3$.
\end{definition}

An instance with fewer queries, or with dimension below $d$, is an instance of the larger size after padding:
zero queries add rows we ignore, and zero coordinates leave every logit unchanged. Inputs are rational
numbers of $O(\log(n/\eps))$ bits, and the algorithms of \cref{sec:threshold} use arithmetic operations on
numbers of this length, including the exponential function evaluated to relative precision $\eps/100$; the
polynomial method of \cref{sec:precision} uses exact rational arithmetic on numbers of $O(\log^2n)$ bits. The
following stability fact is used throughout.

\begin{restatable}[Logit perturbation]{lemma}{lemperturb}\label[lemma]{lem:perturb}
Let two instances share their values and have logits $\ell_{ij}$ and $\ell'_{ij}$ with
$|\ell_{ij}-\ell'_{ij}|\le\eta$ for all $j$ and a fixed row $i$. Then
$\|o_i-o'_i\|_\infty\le e^{2\eta}-1$.
\end{restatable}

\subsection{Hypotheses after the refutation}\label{sec:hyp}

\emph{Orthogonal Vectors} ($\OV_{n,D}$) asks whether two given lists $A$ and $B$ of $n$ vectors each in
$\{0,1\}^D$ contain an orthogonal pair. Repetitions are allowed, and the size of a list counts its entries; all
collections of vectors in this paper, such as the instances of \cref{fact:williams,fact:chen,lem:magap}, are lists in
this sense, and $a\in A$ ranges over the entries of $A$. Brute force takes time $O(n^2D)$. For $D=c\log n$ the best algorithm takes time
$n^{2-1/O(\log c)}$~\cite{AWY15,CW16}. All hypotheses below are about randomized algorithms with error
probability at most $1/3$.

\begin{hypothesis}[Low-dimensional OV hypothesis, LDOV]\label[hypothesis]{hyp:ldov}
For every $\gamma>0$ there is an integer $c\ge1$ such that $\OV_{n,\lceil c\log n\rceil}$ cannot be solved
in time $O(n^{2-\gamma})$.
\end{hypothesis}

\begin{hypothesis}[CNF-SETH]\label[hypothesis]{hyp:cnfseth}
For every $\gamma>0$ there is $c_0\ge1$ such that satisfiability of CNF formulas with $N$ variables and at
most $N^{c_0}$ clauses cannot be decided in time $O(2^{(1-\gamma)N})$.
\end{hypothesis}

\begin{hypothesis}[CNF-SETH with clause exponent $c_0$]\label[hypothesis]{hyp:cnfsethc}
For a constant $c_0\ge1$, the hypothesis $\mathrm{CNF\text{-}SETH}_{c_0}$ states that for every
$\gamma>0$, satisfiability of CNF formulas with $N$ variables and at most $N^{c_0}$ clauses cannot be
decided in time $O(2^{(1-\gamma)N})$.
\end{hypothesis}

$\mathrm{CNF\text{-}SETH}_{c_0}$ implies CNF-SETH, and it gets stronger as $c_0$ decreases. Williams'
reduction~\cite{Wil05} connects these hypotheses to $\OV$.

\begin{restatable}[Williams~\cite{Wil05}]{fact}{factwilliams}\label[fact]{fact:williams}
A CNF formula with $N$ variables, $N$ even, and $M$ clauses can be transformed in time
$2^{N/2}\poly(N,M)$ into an instance of $\OV_{n,M}$ with $n=2^{N/2}$ that has an orthogonal pair if and
only if the formula is satisfiable.
\end{restatable}

So CNF-SETH implies that for every $\gamma>0$ there is $c_0$ such that $\OV_{n,D}$ with
$D=\lceil(2\log n)^{c_0}\rceil$ has no $O(n^{2-\gamma})$ algorithm, and $\mathrm{CNF\text{-}SETH}_{c_0}$ gives
the same with one exponent $c_0$ for all $\gamma$. Before the refutation, SETH implied
\cref{hyp:ldov} through the sparsification lemma~\cite{IPZ01}, which reduces $k$-SAT to $k$-SAT with
linearly many clauses. This route is closed: CNF-SAT with $O(N)$ clauses of arbitrary width is solvable
in time $O(2^{\eps N})$ for every $\eps>0$~\cite[Proposition~6.1]{Li26}, so
$\mathrm{CNF\text{-}SETH}_1$ is false, and no hypothesis about satisfiability that is still open is known to
imply \cref{hyp:ldov}. $\mathrm{CNF\text{-}SETH}_{c_0}$ is open for every $c_0>1$. The same applies to the
$k$-party version: SETH implied that $k$-OV in dimension $c\log n$ needs time $n^{k-o(1)}$, while CNF-SETH,
by splitting the variables into $k$ parts, gives this in dimension $(\log n)^{O(1)}$.

\subsection{Imported theorems}\label{sec:imported}

Three results are used as black boxes. The first packages the distributed PCP of Abboud, Rubinstein and
Williams~\cite{ARW17}, made efficient by Rubinstein~\cite{Rub18} with algebraic-geometry codes, as stated by
Chen~\cite{Che18}. The \emph{Boolean Max-IP} problem asks for the largest inner product between a vector
of one list and a vector of another, each of $n$ vectors in $\{0,1\}^d$.

\begin{fact}[{\cite[Lemma~3.3 and its proof in Appendix~D]{Che18}}]\label[fact]{fact:chen}
For every integer $c\ge1$ and real $\eps\in(0,1]$ there is $n_0$ such that for all $n\ge n_0$ and every real
$\tau\in[4,n]$, an instance $(A,B)$ of $\OV_{n,\lceil c\log n\rceil}$ can be mapped to at most $2n^{\eps}$
instances $(A_\psi,B_\psi)$ of Boolean Max-IP, each with $n$ vectors per side in a dimension
$d_{\mathrm C}\le\tau^{\poly(c/\eps)}\log n$, and to an integer $T$ with $c\log n\le T\le d_{\mathrm C}$, such that:
\begin{enumerate}[label=(\roman*)]
\item every inner product between a vector of $A_\psi$ and a vector of $B_\psi$ lies in $[0,T]$;
\item if $(A,B)$ has an orthogonal pair, then some instance has a pair with inner product $T$;
\item otherwise every pair in every instance has inner product at most $T/\tau$;
\item the map works vector by vector: there are maps $x(\psi,\cdot)$ and $y$, which depend only on $n$, $c$,
$\eps$ and $\tau$, with $A_\psi=(x(\psi,a))_{a\in A}$ and $B_\psi=(y(b))_{b\in B}$, and for all
$a,b\in\{0,1\}^{\lceil c\log n\rceil}$, $\ip{x(\psi,a)}{y(b)}=T$ for some $\psi$ if $\ip ab=0$, and
$\ip{x(\psi,a)}{y(b)}\le T/\tau$ for all $\psi$ if $\ip ab\ge1$.
\end{enumerate}
The instances can be computed in time $n^{1+\eps}d_{\mathrm C}\poly(\log n)$.
\end{fact}

Items (i) and (iv), the integer $T$ and the running time are read off the proof. There, $T=2^r$ is the number
of random strings of an amplified protocol, and $\psi$ ranges over Merlin's proofs. The vector $y(b)$ has
exactly one coordinate equal to $1$ in each of the $T$ blocks indexed by the random strings, at Bob's message
for $b$, which depends only on $b$ and the random string~\cite[Definition~2.6]{Che18}; so $T\le d_{\mathrm C}$. The
coordinates of $x(\psi,a)$ record whether Alice, holding $a$ and the proof $\psi$, accepts a given message on a
given random string, so $\ip{x(\psi,a)}{y(b)}$ is the number of random strings on which Alice accepts, and (iv) is
the completeness and soundness of the protocol. Every coordinate is a predicate of the computationally efficient
protocol of~\cite{Rub18}. The base protocol is the unrepeated one inside Rubinstein's proof
of~\cite[Theorem~3.1]{Rub18}: with $s$ a constant depending on $c/\eps$, it uses $\log m+O(1)$ coins, has perfect
completeness and soundness at most $9/10$. An expander walk of length $O(\log\tau)$ brings the soundness to $1/\tau$
with $\log m+O(\log\tau)$ coins; Chen~\cite[Lemma~D.2]{Che18} carries this out from soundness $1/2$, and the hitting
property of expander walks gives the same from soundness $9/10$. Padding the protocol with $O(1)$ unused coins makes
$T\ge m$ and multiplies the dimension by a constant. This is why $T=O(\tau^{O(1)}\log n)$ and the dimension stays
$O(\log n)$ for constant $\tau$. Chen states the lemma for
every $\tau\ge2$ and applies it with $\tau$ a function of $n$~\cite[Corollary~3.4]{Che18}; in the construction,
$n_0$ comes only from the parameters of Rubinstein's protocol, which depend on $c$ and $\eps$ but not on $\tau$. For dimensions $D=\omega(\log n)$ we use the underlying protocol directly. In a
\emph{one-message MA protocol} for disjointness, Merlin sends a proof to Alice, Alice and Bob share uniformly
random coins, Bob sends one message to Alice, and Alice accepts or rejects.

\begin{fact}[{\cite[Theorem~3.1]{Rub18}}]\label[fact]{fact:rub}
There are absolute constants $a_1,a_2,a_3$ such that for all integers $m$ and $s\in[2,m]$ there is a
computationally efficient one-message MA protocol for disjointness of $X,Y\subseteq[m]$ in which
Merlin sends Alice at most $a_1(m/s)\log s$ bits, Alice and Bob share at most $a_2\log m$ uniform coins, and
Bob sends Alice at most $a_3s\log s$ bits that depend only on $Y$ and the coins. If
$X\cap Y=\emptyset$, some proof makes Alice accept for all coins. If $X\cap Y\ne\emptyset$, Alice
accepts with probability at most $1/2$ for every proof.
\end{fact}

The third result is Razborov's corruption bound for disjointness. Write $\DISJ_D(x,y)=1$ if
$x,y\in\{0,1\}^D$ are disjoint, that is, orthogonal.

\begin{fact}[Razborov~\cite{Raz92}]\label[fact]{fact:razborov}
There are absolute constants $\alpha_1,\eps_1>0$ and, for every $D\ge1$, a distribution $\mu$ on
$\{0,1\}^D\times\{0,1\}^D$ with $\mu(\DISJ_D^{-1}(1))=3/4$ such that every rectangle $X\times Y$
satisfies
$\mu\bigl((X\times Y)\cap\DISJ_D^{-1}(0)\bigr)\ge\alpha_1\,\mu\bigl((X\times Y)\cap\DISJ_D^{-1}(1)\bigr)-2^{-\eps_1 D}$.
\end{fact}

Razborov proves this for $D=4\ell-1$; for other $D$, place the distribution on the first $4\ell-1\ge D-4$
coordinates and decrease $\eps_1$, and for $D\le6$ take any distribution with the stated mass and a small
$\eps_1$. The direction matters: rectangles that are mostly disjoint must be small. The converse fails, since
$\{x\ni i\}\times\{y\ni i\}$ contains only intersecting pairs.

\section{The concentration threshold}\label{sec:threshold}

This section proves \cref{thm:A}. The upper bound is uniform sampling; its cost is governed by how much
weight a single key can receive. The lower bounds show that under \cref{hyp:ldov} this cost cannot be improved
by a polynomial factor at any spread, and that once the spread allows one key to outweigh all others together,
constant precision already needs quadratic time.

\subsection{Sampling}\label{sec:sampling}

\begin{restatable}[Sampling]{proposition}{thmsampling}\label[proposition]{thm:sampling}
Consider an attention instance with $n$ queries, $n'$ keys, dimension $d$ and $d_v$ value coordinates.
Let $F\ge1$ satisfy $F\ge n'\pi_{ij}$ for all $i,j$, and let $\eps,\delta\in(0,1]$. There is a randomized
algorithm that, with probability at least $1-\delta$, outputs $\tilde o_i$ with
$\|\tilde o_i-o_i\|_\infty\le\eps$ for all $i$, using $O(nm(d+d_v))$ operations with
\[
m=\Bigl\lceil 40\,F\ln\bigl(2n(1+d_v)/\delta\bigr)/\eps^2\Bigr\rceil .
\]
Every instance with spread at most $\Spread$ satisfies the hypothesis with $F=e^{\Spread}$.
\end{restatable}

The algorithm samples $m$ keys uniformly with replacement for each query and returns the
self-normalized average $\sum_s e^{\ell_{ij_s}}v_{j_s}/\sum_s e^{\ell_{ij_s}}$. Bernstein's inequality
controls numerator and denominator, because the variance of a weight is at most its mean times its
maximum (\cref{app:sampling}). The quantity $n'\max_j\pi_{ij}$ is the factor by which the largest
attention weight exceeds the uniform weight $1/n'$, so the cost is $n^2$ times the largest attention
weight, up to the factor $(d+d_v)\log n/\eps^2$.

\begin{corollary}\label[corollary]{cor:sampling}
For every $\kappa\in[0,1]$ and $\eps\in(0,1]$, $\ATT(n,d,\kappa\ln n,\eps)$ can be solved in time
$O(n^{1+\kappa}d\log(nd)/\eps^2)$. The same holds for instances in which every attention weight is at most
$n^{\kappa-1}$.
\end{corollary}

\begin{proof}
Apply \cref{thm:sampling} with $n'=n$, $\delta=1/3$, $d_v\le d$ and $F=e^{\kappa\ln n}=n^{\kappa}$,
respectively $F=n\cdot n^{\kappa-1}$.
\end{proof}

Sampling keys is the idea behind several practical attention approximations, such as
KDEformer~\cite{ZHDK23} and HyperAttention~\cite{HJKMWZ24}, whose guarantees are stated in terms of
column norms of the attention matrix and stable ranks. \Cref{thm:sampling} is the simplest member of this
family, and under \cref{hyp:ldov}, \cref{cor:exponent} below shows that its exponent is optimal in terms of the
spread.

\subsection{Quadratic time above the threshold}\label{sec:ldov-lb}

\begin{restatable}[Hardness above the threshold]{theorem}{thmldovlb}\label{thm:ldovlb}
Assume \cref{hyp:ldov}. For all $\gamma\in(0,1)$ and $\theta\in(0,1]$ there is a constant $C\ge1$ such that for
every $\eps\in(0,1/2)$, $\ATT(n,\lceil C\log n\rceil,(1+\theta)\ln n,\eps)$ cannot be solved in time
$O(n^{2-\gamma})$. This holds already for instances with $d_v=1$, values in $\{0,1\}$, and all logits in
$[0,(1+\theta)\ln n]$.
\end{restatable}

For values in $\{0,1\}$, precision $1/2$ is trivial: output $1/2$ everywhere. For such values,
\cref{thm:ldovlb} therefore covers every nontrivial constant precision. The proof gives a constant $C$ that is
polynomial in $1/\theta$, with a degree that depends on $\gamma$ and on the constant of \cref{hyp:ldov}; so in a
fixed dimension $C\log n$ the hardness holds at spread $(1+C^{-\Omega_\gamma(1)})\ln n$.

\begin{proof}[Proof idea]
Take the gap instances of \cref{fact:chen} with $\tau\ge4/\theta$: every inner product lies in $[0,T]$,
a YES instance has a pair at $T$, and a NO instance has all pairs at most $T/\tau$. Let $\eta=(1-2\eps)/4$.
Scale the vectors by $\lambda\approx(\ln n+2\ln(1/\eta))/((1-1/\tau)T)$ and add one dummy key whose logit sits
$\ln((1-\eta)/\eta)$ below the top value $\lambda T$. If some key of a row is at $\lambda T$, the real keys of
that row carry at least $1-\eta$ of its weight. In a NO instance they carry at most $\eta$, because each lies
$\lambda T(1-1/\tau)$ below the top. All logits lie in $[0,\lambda T]$, and $\lambda T\le(1+\theta)\ln n$ for
large $n$. Each of the at most $2n^{\gamma/4}$ instances takes $O(\log n)$ attention calls, so an
$O(n^{2-\gamma})$ algorithm gives an $O(n^{2-\gamma/2})$ algorithm for $\OV$. \Cref{app:ldov-lb} gives the
details.
\end{proof}

\Cref{fact:chen} allows the gap $\tau$ to grow with $n$. With $\tau=\lceil\log n\rceil$ the same proof gives an
additive version, at the price of polylogarithmic dimension.

\begin{restatable}[Additive version]{corollary}{corladditive}\label[corollary]{cor:additive}
Assume \cref{hyp:ldov}. For all $\gamma\in(0,1)$ and $\eps\in(0,1/2)$ there is $C\ge1$ such that
$\ATT\bigl(n,\lceil(\log n)^C\rceil,\ln n+2\ln\frac{4}{1-2\eps}+2,\eps\bigr)$ cannot be solved in time
$O(n^{2-\gamma})$. For $\eps=1/6$ the spread is below $\ln n+6$. This holds already for instances with $d_v=1$ and values
in $\{0,1\}$.
\end{restatable}

\begin{remark}[Values in $\{-1,1\}$]\label[remark]{rem:pm}
Replacing every value $v$ by $2v-1$ maps an attention instance with values in $\{0,1\}$ to an instance with the same
logits and values in $\{-1,1\}$, and every output $o$ to $2o-1$. So an algorithm with precision $\eps$ on the new
instances gives one with precision $\eps/2$ on the old ones, at the cost of $O(n)$ further operations when $d_v=1$.
Hence \cref{thm:ldovlb}, and \cref{thm:curve,thm:belowtwo} below, hold for every $\eps\in(0,1)$ on instances with values
in $\{-1,1\}$, and so does \cref{cor:additive} with spread $\ln n+2\ln\frac{4}{1-\eps}+2$. With values in $[-1,1]$, precision
$1$ is trivial: output $0$ everywhere. So these results cover every nontrivial constant precision.
\end{remark}

\subsection{The exponent below the threshold}\label{sec:curve}

Below the threshold, splitting the keys into groups gives a matching lower bound at every spread.

\begin{restatable}[Hardness below the threshold]{theorem}{thmcurve}\label{thm:curve}
Assume \cref{hyp:ldov}. For all $\alpha\in(0,1]$, $\gamma\in(0,\alpha)$ and $\theta\in(0,1]$ there is a constant
$C\ge1$ such that for every $\eps\in(0,1/2)$, $\ATT(n,\lceil C\log n\rceil,(1+\theta)\alpha\ln n,\eps)$ cannot be
solved in time $O(n^{1+\alpha-\gamma})$. This holds already for instances with $d_v=1$, values in $\{0,1\}$, and all
logits in $[0,(1+\theta)\alpha\ln n]$.
\end{restatable}

\begin{proof}[Proof idea]
Under \cref{hyp:ldov}, $\OV$ with $n$ vectors on one side and $n^{\alpha}$ on the other needs time
$n^{1+\alpha-o(1)}$, because splitting one side of a balanced instance into $n^{1-\alpha}$ groups gives $n^{1-\alpha}$
such instances. The gadget of \cref{thm:ldovlb}, applied to one group through the vector-by-vector form of
\cref{fact:chen}, has $n^{\alpha}$ real keys, so a top logit $\alpha\ln n+O(1)$ above the others suffices. Copying
every key, the dummy key included, about $n^{1-\alpha}$ times multiplies every term of the numerator and of the
denominator of the softmax by the same factor, so it leaves the outputs and the spread unchanged and brings the
number of keys to between $n$ and $2n$. An algorithm faster than
$n^{1+\alpha-\gamma}$ on these instances would solve all groups in time $n^{2-\Omega(\gamma)}$. \Cref{app:curve}
gives the details.
\end{proof}

\begin{corollary}[The exponent]\label[corollary]{cor:exponent}
Fix $\eps\in(0,1)$ and $\kappa>0$. Then $\ATT(n,d,\kappa\ln n,\eps)$ can be solved in time
$n^{1+\min\{\kappa,1\}+o(1)}$ for every $d\le n^{o(1)}$. Under \cref{hyp:ldov}, for every $\gamma>0$ there is $C$
such that $\ATT(n,d,\kappa\ln n,\eps)$ has no $O(n^{1+\min\{\kappa,1\}-\gamma})$ algorithm for any $d$ with
$\lceil C\log n\rceil\le d\le n^{o(1)}$. This holds already for instances with $d_v=1$ and values in $\{-1,1\}$, and with
values in $\{0,1\}$ if $\eps<1/2$.
\end{corollary}

\begin{proof}
Let $\kappa'=\min\{\kappa,1\}$. For $\kappa<1$ the first part is \cref{cor:sampling}; for $\kappa\ge1$ direct computation
takes $O(n^2d)$ operations, with the exponentials evaluated as in step \sref{1}{6} of the proof of \cref{thm:sampling}.
For the second part it suffices to treat $\gamma<\kappa'/2$: for larger $\gamma$, the constant $C$ for $\kappa'/4$ works,
since an $O(n^{1+\kappa'-\gamma})$ algorithm is an $O(n^{1+\kappa'-\kappa'/4})$ algorithm. Choose $\theta\in(0,1]$ with
$\kappa'/(1+\theta)\ge\kappa'-\gamma/2$ and let $\alpha=\kappa'/(1+\theta)$. Then $\gamma/2<\kappa'/4<\alpha$, and for $\eps<1/2$,
\cref{thm:curve} for $\alpha$, $\gamma/2$ and $\theta$ gives $C$ such that spread $(1+\theta)\alpha\ln n=\kappa'\ln n$ has no
$O(n^{1+\alpha-\gamma/2})$ algorithm in dimension $\lceil C\log n\rceil$, already for $d_v=1$ and values in $\{0,1\}$. Since
$1+\alpha-\gamma/2\ge1+\kappa'-\gamma$ and $\kappa'\le\kappa$, this proves the claim in that dimension. For every $\eps\in(0,1)$
and values in $\{-1,1\}$, the same $C$ works by \cref{rem:pm} at precision $\eps/2$; the further $O(n)$ operations are
absorbed, since $1+\kappa'-\gamma>1$. Padding with zero coordinates preserves logits, and for $d\le n^{o(1)}$ writing the
padded instance takes $n^{1+o(1)}$ operations, which are absorbed too. So the bound holds for every $d$ with
$\lceil C\log n\rceil\le d\le n^{o(1)}$.
\end{proof}

So under \cref{hyp:ldov}, at every nontrivial constant precision and in every dimension between $\omega(\log n)$ and $n^{o(1)}$, the time
exponent of attention with spread $\kappa\ln n$ is exactly $1+\min\{\kappa,1\}$: up to factors $n^{o(1)}$ the cost is $n\cdot e^{\Spread}$ until
it reaches $n^2$, and uniform sampling is optimal. The transition to quadratic time sits at $\Spread=\ln n$, the
spread at which a single key can first outweigh all others together. At spread $(1-\theta)\ln n$ every attention
weight is at most $e^{\Spread}/n=n^{-\theta}$, and sampling sees enough keys. At spread $(1+\theta)\ln n$ a row can put
almost all of its weight on the keys at the top logit, and deciding whether such a row exists is as hard as $\OV$. For each $\gamma>0$ the lower bounds
hold in dimension $C\log n$ for a constant $C$ that depends on $\kappa$ and $\gamma$; in polylogarithmic dimension,
\cref{cor:additive} reaches spread $\ln n+O(1)$. Below dimension $C\log n$ the dimension matters: for constant $d$,
Gupta et al.~\cite{GHSXY25} compute attention in time $\tilde O(n^{2-1/d})$ at every spread.

The spread is a worst-case parameter. A single key with a large logit in every row, such as an attention sink,
makes the spread large while the other keys remain cheap to sample, and methods such as
HyperAttention~\cite{HJKMWZ24} find and remove such keys first. In the instances of \cref{thm:ldovlb} the
difficulty is to decide whether some row has a key at the top logit; Haverbeck et
al.~\cite[Theorem~5.1]{HAPTP26} show directly that finding the keys that carry most of the weight is hard.

\paragraph{Comparison with the bounded-entry threshold.}
In the normalization of Alman and Song, \cref{cor:sampling} applies whenever $B\le\sqrt{(1-\theta)\ln n/2}$,
because $\Spread\le 2B^2$. \Cref{thm:ldovlb} gives instances with $B=O_{\gamma,\theta,\eps}(\sqrt{\log n})$
(\cref{rem:entries}), so the threshold $B=\Theta(\sqrt{\log n})$ of~\cite{AS23} holds at constant
precision, under \cref{hyp:ldov}. In terms of $B$ the constant remains open: $2B^2$ bounds the spread only up to a
factor that depends on how many coordinates of the vectors are nonzero. In terms of the spread it is exact. Haverbeck et al.~\cite[Theorem~3.7]{HAPTP26} prove hardness at every nontrivial constant precision
(additive error below $1/2$ for values in $[0,1]$, relative error below $1$) with
$d=C_d\log n$ and $B=C_B\sqrt{\log n}$, for constants $C_d,C_B$ that depend on the precision and are not
specified; their reduction also goes through Rubinstein's gap problem, so it rests on \cref{hyp:ldov} as well.
Gupta et al.~\cite[Theorem~5.7]{GHSXY25} give hardness at $d=\Theta(\log n)$ with entries $\ln2$ in the
unnormalized form, that is, with spread $\Theta(\log n)$ and polynomial precision.

\section{Precision and dimension move the threshold}\label{sec:precision}

The threshold $\Spread=\ln n$ is a statement about constant precision. Precision $1/\poly(n)$, as
in~\cite{AS23}, keeps errors small when attention layers are composed. At that precision the picture changes:
there is no single constant, higher precision makes smaller spreads hard, and, unlike at constant precision,
the dimension matters. This section proves \cref{thm:B}. We write the precision as $n^{-\beta}$.

\subsection{Counting modulo \texorpdfstring{$r+1$}{r+1}}\label{sec:parity}

Gupta et al.~\cite[Theorem~5.7 and Lemma~5.8]{GHSXY25} observed that attention with logits $(\ln2)\ip ab$ and
precision $n^{-O(1)}$ reveals the parity of the number of orthogonal partners of $a$. The point is that
$\sum_b2^{\ip ab}$ is an integer whose parity is the parity of the number of $b$ with $\ip ab=0$. We make two
changes. The base $1+1/r$ instead of $2$ makes the logits $\ln(1+1/r)\ip ab$ small, while
$r^m\sum_b(1+1/r)^{\ip ab}$ is still an integer that determines the number of orthogonal partners modulo $r+1$.
And counting intersecting \emph{blocks} instead of intersecting coordinates reduces the number of digits
that must be resolved, at the price of dimension. For a partition of $[m]$ into $K$ blocks, let
\[
F(a,b)=\bigl|\{t\le K:\ a\text{ and }b\text{ share a one in block }t\}\bigr|.
\]
Then $F(a,b)=0$ exactly when $a\perp b$, and $F(a,b)=\ip{\phi(a)}{\psi(b)}$ for vectors of dimension
$\sum_t(2^{|B_t|}-1)$, by inclusion--exclusion inside each block (\cref{app:parity}).

\begin{restatable}[Precision lower bound]{theorem}{thmparity}\label{thm:parity}
Assume \cref{hyp:ldov}. For every $\gamma\in(0,1)$ there is an integer $c\ge1$ with the following property.
Let $r,w:\N\to\N$ be computable in time $O(n)$, with $r(n),w(n)\ge1$ for all $n$, and $r(n)\le n$ and
$w(n)\le\frac12\log n$ for all large $n$. Let
\[
K=\bigl\lceil\lceil c\log n\rceil/w\bigr\rceil,\qquad d=K(2^w-1),\qquad \Spread=K\ln(1+1/r),\qquad
\eps=\frac{1}{64\,n\,(r+1)^{2K}},
\]
with $r=r(n)$ and $w=w(n)$. Then $\ATT(n,d,\Spread,\eps)$ cannot be solved in time $O(n^{2-\gamma})$. This holds
already for $d_v=1$, values in $\{0,1\}$, and all logits in $[0,\Spread]$.
\end{restatable}

Here $w$ is the size of the blocks. With $w=1$ the blocks are single coordinates, $F(a,b)=\ip ab$, and the
dimension is $K=\lceil c\log n\rceil$.

\begin{proof}[Proof idea]
Fix $a\in A$, keep each $b\in B$ with probability $1/2$, and replace the dropped vectors by the all-ones
vector, which shares a one with every $a\ne0$. The queries are $\lambda\phi(a)$ with $\lambda\approx\ln(1+1/r)$,
the keys are $\psi$ of the kept vectors, and $n$ further keys equal to $0$ carry value $1$. The output of $a$
is $n/(n+S_a)$ with $S_a=\sum_b(1+1/r)^{F(a,b)}$. If the vectors of the $\OV$ instance have $K_0\le K$ blocks,
precision $\eps$ recovers the integer $r^{K_0}S_a$ exactly. Modulo $r+1$, every term with $F\ge1$ vanishes, so
$r^{K_0}S_a\equiv r^{K_0}N_a$, where $N_a$ is the number of kept orthogonal partners of $a$, and $r^{K_0}$ is
invertible modulo $r+1$. If $a$ has an orthogonal partner, then $N_a\not\equiv0\pmod{r+1}$ with probability at
least $1/2$. Four rounds detect an orthogonal pair with probability $15/16$. \Cref{app:parity} gives the
details.
\end{proof}

Three choices of the parameters give the following.

\begin{corollary}\label[corollary]{cor:parity}
Assume \cref{hyp:ldov}, and let $\gamma\in(0,1)$ and $c$ be as in \cref{thm:parity}. None of the following can be
solved in time $O(n^{2-\gamma})$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Dimension $\lceil c\log n\rceil$.} For every $\kappa>0$: spread $\kappa\ln n$ at precision
\[
\frac{1}{64\,(c_\kappa+3)^2\,n^{1+2c\log(c_\kappa+3)}},\qquad c_\kappa=\frac{c}{\kappa\ln2};
\]
and spread $1$ at precision $n^{-O(c\log(c\log n))}$.
\item \emph{Polylogarithmic dimension.} For every rational $C'>0$: dimension $(\log n)^{1+C'}$, spread at most
$\frac{c\ln2}{C'}\cdot\frac{\log n}{\log\log n}+1$, and precision $n^{-1-\zeta}$ with
$\zeta=O(c/(C'\log\log n))$.
\item \emph{Polynomial dimension.} For every rational $\delta\in(0,1/2]$: dimension $(c/\delta+2)n^{\delta}$, spread
$(c/\delta+2)\ln2$, precision $1/(64\cdot4^{c/\delta+2}n)$.
\end{enumerate}
\end{corollary}

\begin{proof}
All statements are for large $n$. Where the formulas below give $r$ or $w$ a value below $1$, which happens only
for small $n$, we use $1$ instead; then $r(n)\le n$ and $w(n)\le\frac12\log n$ hold for all large $n$. For (a),
take $w=1$, so $K=\lceil c\log n\rceil\le c\log n+1$ and $\eps\ge1/(64(r+1)^2n^{1+2c\log(r+1)})$. With the constant
$r=\lceil c_\kappa\rceil+1$, the spread is at most $(c\log n+1)/r\le\kappa\ln n$ for $n\ge e^{1/\kappa}$, because
$r\kappa\ln n\ge c\log n+\kappa\ln n$, and $r+1\le c_\kappa+3$. With $r(n)=\lceil c\log n\rceil$, the spread is
at most $K/r=1$ and $\eps=n^{-O(c\log(c\log n))}$. For (b), take $r=1$ and $w=\lceil C'\log\log n\rceil$: then
$K\le(c\log n+1)/(C'\log\log n)+1$, the spread is $K\ln2$, the dimension is at most $2K(\log n)^{C'}\le(\log n)^{1+C'}$,
and $\eps=1/(64n4^K)$. For (c), take $r=1$ and $w=\lfloor\delta\log n\rfloor$: then $K\le c/\delta+2$, the dimension is
at most $K\,n^{\delta}$, and $\eps=1/(64n4^K)$.
\end{proof}

\begin{remark}[Bounded entries]\label[remark]{rem:entries2}
In the normalization of~\cite{AS23}, case (a) with $r(n)=\lceil c\log n\rceil$ has bounded entries. There $w=1$,
$\phi(a)=a$ and $\psi(b)=b$, so an instance of size $n$ in the proof of \cref{thm:parity} has dimension
$d=K=\lceil c\log n\rceil=r$, queries $\lambda'a$ with $0<\lambda'\le\ln(1+1/r)\le1/d$, and keys in $\{0,1\}^d$ after
padding. Rescaling the queries by a rational $s\in[\sqrt{d/\lambda'},2\sqrt{d/\lambda'}]$ and the keys by $d/s$, as in
\cref{rem:entries}, writes the same logits as $\ip qk/d$ with all entries bounded by $2\sqrt{d\lambda'}\le2$. So entries
bounded by $2$ are already hard at precision $n^{-O(c\log(c\log n))}$.
\end{remark}

\subsection{The polynomial method}\label{sec:polymethod}

On the algorithmic side, the polynomial method of Alman and Song~\cite{AS23} replaces $e^x$ by a
polynomial on the range of the logits. For dimension $O(\log n)$ and precision $n^{-\beta}$ it handles every
spread below a constant multiple of $\ln n$, with a constant that tends to $0$ as $\beta$ grows.

\begin{restatable}[Polynomial method]{proposition}{thmpoly}\label[proposition]{thm:poly}
For all $C\ge1$, $\beta\ge1$ and $\eta\in(0,1)$ there is $\kappa=\kappa(C,\beta,\eta)>0$ such that the following
holds for all sufficiently large $n$. Every attention instance with $n$ queries, $n$ keys, dimension
$d\le C\log n$, $d_v\le d$ value coordinates and spread at most $\kappa\ln n$ can be solved to precision $n^{-\beta}$
deterministically with $O(n^{1+\eta})$ arithmetic operations on rationals of $O(\log^2n)$ bits.
\end{restatable}

This is the method of~\cite{AS23} with the dependence on $\beta$ and on the spread made explicit. The proof first
shifts each row by its first logit, through one extra coordinate equal to $-\ip{q_i}{k_1}$ in
$q_i$ and to $1$ in every key, so that all logits lie in $[-\kappa\ln n,\kappa\ln n]$, and rounds the entries to a
grid of $O(\log n)$ bits; then a Taylor polynomial of degree $g=\Theta(\beta\log n/\log(\beta/\kappa))$ has rank
$\binom{d+g}{g}=n^{O(\eta)}$ (\cref{app:polymethod}).

\begin{corollary}[Precision decides the threshold]\label[corollary]{cor:precision}
Assume \cref{hyp:ldov}. For every $\gamma\in(0,1)$ there is $C_\gamma$ such that the following holds for instances
of dimension at most $C_\gamma\log n$. For every $\beta\ge1$ there is $\kappa_{\mathrm{easy}}(\beta)>0$ such that spread
$\kappa_{\mathrm{easy}}(\beta)\ln n$ at precision $n^{-\beta}$ can be solved in time $O(n^{2-\gamma})$. For every $\kappa>0$
there is $\beta_{\mathrm{hard}}(\kappa)=O(C_\gamma\log(2+C_\gamma/\kappa))$ such that spread $\kappa\ln n$ at precision
$n^{-\beta_{\mathrm{hard}}(\kappa)}$ cannot. So the largest spread, in units of $\ln n$, that can be handled in time
$O(n^{2-\gamma})$ at precision $n^{-\beta}$ is positive for every $\beta$ and tends to $0$ as $\beta\to\infty$.
\end{corollary}

\begin{proof}
Let $c$ be the integer of \cref{thm:parity} for $\gamma$, and $C_\gamma=c+1$. The first claim is \cref{thm:poly}
with $C=C_\gamma$ and $\eta=(1-\gamma)/2$, since $O(n^{1+\eta})$ operations on $O(\log^2n)$-bit numbers take time
$O(n^{2-\gamma})$. The second is \cref{cor:parity}(a), whose precision is $n^{-O(c\log(2+c/\kappa))}$. Every fixed
$\kappa>0$ is therefore hard at precision $n^{-\beta_{\mathrm{hard}}(\kappa)}$, so the largest solvable spread at precision
$n^{-\beta}$ is below $\kappa\ln n$ once $\beta\ge\beta_{\mathrm{hard}}(\kappa)$.
\end{proof}

\subsection{Dimension matters at high precision}\label{sec:dimension}

At constant precision the dimension does not affect the exponent once it is at least $C\log n$:
\cref{thm:sampling} works in every dimension, and \cref{thm:ldovlb,thm:curve} need only $C\log n$. At precision
about $1/n$ it matters a great deal. In dimension $O(\log n)$ and at precision $n^{-1-O(1/\log\log n)}$, the boundary
between easy and hard spreads is $\Theta(\log n)$: spread $\kappa\ln n$
is easy for some $\kappa>0$ by \cref{thm:poly} with $\beta=2$, and spread $(1+\theta)\ln n$ is hard by
\cref{thm:ldovlb}, because hardness at constant precision carries over to every finer precision. By
\cref{cor:parity}, the hard spread falls to $O(\log n/\log\log n)$ in dimension $(\log n)^{1+C'}$ for every $C'>0$,
and to $O(1)$ in dimension $n^{\delta}$. The mechanism is a trade-off between three parameters of
\cref{thm:parity}: blocks of size $w$ divide the number $K$ of digits, and with it the spread $K\ln(1+1/r)$, by $w$,
and take the $w$-th root of the excess $(r+1)^{2K}$ in the precision, while the dimension $K(2^w-1)$ grows
exponentially in $w$.

The upper bound of \cref{thm:poly} degrades with the dimension as well.

\begin{restatable}[Polynomial method in higher dimension]{proposition}{proppolyhigh}\label[proposition]{prop:polyhigh}
Let $C>1$, $\beta\ge1$ and $\eta\in(0,1)$ with $4(\beta+5)(C-1)<\eta$, and let $a\in(4(\beta+5)(C-1)/\eta,\,1]$. For all
sufficiently large $n$, every attention instance with $n$ queries, $n$ keys, dimension $d\le(\log n)^C$, $d_v\le d$
value coordinates and spread at most $(\log n)^{1-a}$ can be solved to precision $n^{-\beta}$ deterministically with
$O(n^{1+\eta})$ arithmetic operations on rationals of $O(\log^2n)$ bits.
\end{restatable}

The proof (\cref{app:dimension}) is that of \cref{thm:poly} with a Taylor polynomial of degree
$g=\lceil2(\beta+5)\ln n/(a\ln\ln n)\rceil$, which has $n^{(1+o(1))2(\beta+5)(C-1)/a}$ monomials in dimension
$(\log n)^C$. So in dimension $(\log n)^C$ with $C<1+\eta/(4(\beta+5))$, the method handles spread $(\log n)^{1-a}$ for
every $a\in(4(\beta+5)(C-1)/\eta,1]$, below the spread $O(\log n/\log\log n)$ that \cref{cor:parity}(b) makes hard at every
precision $n^{-\beta}$ with $\beta>1$. For $C\ge1+\eta/(4(\beta+5))$ the proposition gives nothing.
\Cref{prob:dimension} asks where the threshold lies. Padding with zero coordinates preserves
logits, so every lower bound transfers to every larger dimension $d$ for which $nd$ stays below its time bound.

\section{What satisfiability still supports}\label{sec:sat}

\Cref{thm:ldovlb,thm:curve,thm:parity} rest on \cref{hyp:ldov}, which no open hypothesis about satisfiability is
known to imply. This section asks what CNF-SETH gives instead. The answer depends on the clause exponent of the
hard formulas and on whether the threshold is measured by the spread or by the entry bound $B$.

\subsection{CNF-SETH in polylogarithmic dimension}\label{sec:cnfseth}

Williams' reduction turns CNF-SETH into hardness of $\OV$ in dimension $(\log n)^{O(1)}$. Without a gap,
the softmax must separate one orthogonal pair from $n$ pairs whose inner products are only one larger, so
every unit of inner product costs $\ln n$ in the logit.

\begin{restatable}[CNF-SETH, exact embedding]{proposition}{thmcnfseth}\label[proposition]{thm:cnfseth}
Assume \cref{hyp:cnfseth}. For every $\gamma\in(0,1)$ there is $C\ge1$ such that, with
$d=\lceil(\log n)^C\rceil$, the problem $\ATT(n,d,d\ln(16n),1/6)$ cannot be solved in time
$O(n^{2-\gamma})$. This holds already for $d_v=1$ and values in $\{0,1\}$.
\end{restatable}

The queries are $(-\lambda a,-11/10)$ with $\lambda=\lceil10\ln(14n)\rceil/10$, the keys are $(b,0)$ with value
$1$, and a dummy key $(0,1)$ has value $0$; the proof is in \cref{app:cnfseth}. This is the exact embedding of Gupta
et al.~\cite[Lemma~5.6]{GHSXY25} combined with Williams' reduction. The reductions of Keles, Wijewardena and
Hegde~\cite{KWH23}, proved for every $d=\omega(\log n)$, are exact as well and survive under CNF-SETH in dimension
$(\log n)^{O(1)}$, with the precision they need there (\cref{tab:ledger2}). In terms of the entry bound
of~\cite{AS23}, the instances of \cref{thm:cnfseth} can be written with $B=O(\sqrt{d\log n})$.

\subsection{Clause exponent below two}\label{sec:below-two}

The gap machinery of \cref{fact:chen} needs $\OV$ in dimension $O(\log n)$. Its engine, Rubinstein's
protocol (\cref{fact:rub}), works in every dimension $m$, but the instance grows by the factor $2^p$ for a
proof of $p\approx(m/s)\log s$ bits, and the dimension by the factor $2^{O(s\log s)}$ for Bob's message. With
$m=(2\log n)^{c_0}$ from Williams' reduction and $s\approx m\log m/(\gamma\log n)$, the first factor is at most
$n^{\gamma/8}$, and the second is then $n^{o(1)}$ exactly when $c_0<2$.

\begin{restatable}[Gap instances from MA protocols]{lemma}{lemmagap}\label[lemma]{lem:magap}
Let $m\ge s\ge2$ and $k\ge1$ be integers, and let $p$, $\rho$ and $\ell$ be the lengths of Merlin's proof, of
the coins and of Bob's message in the protocol of \cref{fact:rub} for $(m,s)$. There is a map from
instances $(A,B)$ of $\OV_{n,m}$ to $2^p$ instances of Boolean Max-IP, each with $n$ vectors per side in
dimension $2^{k(\rho+\ell)}$, such that with $T_k=2^{k\rho}$:
\begin{enumerate}[label=(\roman*)]
\item every inner product lies in $[0,T_k]$;
\item if $(A,B)$ has an orthogonal pair, some instance has a pair with inner product $T_k$;
\item otherwise every inner product is at most $2^{-k}T_k$.
\end{enumerate}
The map takes time $2^{p+k(\rho+\ell)}\,nk\poly(m)$.
\end{restatable}

\begin{restatable}[Clause exponent below two]{theorem}{thmbelowtwo}\label{thm:belowtwo}
Assume $\mathrm{CNF\text{-}SETH}_{c_0}$ for some $c_0<2$. For all $\gamma\in(0,1)$, $\theta\in(0,1]$ and
$\eps\in(0,1/2)$ there is $K\ge1$ such that $\ATT(n,d(n),(1+\theta)\ln n,\eps)$ with
$d(n)=\lceil2^{K(\log n)^{c_0-1}(\log\log n)^2}\rceil=n^{o(1)}$ cannot be solved in time $O(n^{2-\gamma})$. This holds
already for instances with $d_v=1$, values in $\{0,1\}$, and all logits in $[0,(1+\theta)\ln n]$.
\end{restatable}

So the lower bound of \cref{thm:ldovlb} at spread $(1+\theta)\ln n$ follows, in dimension $n^{o(1)}$ instead of
$O(\log n)$, from a hypothesis about satisfiability, provided the hard CNF formulas have $N^{c_0}$ clauses for
some $c_0<2$. Formulas with $O(N)$ clauses are easy~\cite[Proposition~6.1]{Li26}, so the relevant range is
$1<c_0<2$, where the question is open: \cite[Proposition~6.1]{Li26} is proved for linearly many clauses, and the
bound $2^{O(k^2N\log\log N/\sqrt{\log N})}$ of~\cite{Cla26} for $k$-CNF is trivial once $k=\omega((\log N)^{1/4})$. The
exponent $2$ in \cref{thm:belowtwo} is a limit of the reduction, not of its analysis (\cref{rem:forced}).

\begin{remark}[The exponent $2$]\label[remark]{rem:forced}
The construction of \cref{lem:magap} applies to every one-message MA protocol for disjointness with perfect
completeness and soundness $1/2$, such as that of \cref{fact:rub}: with $p$-bit proofs and $\ell$-bit messages it
gives $2^p$ instances of dimension at least $2^{\ell}$. Running such a protocol twice with independent coins and
letting Alice announce her decision gives a protocol with $c_M=p$ and $c_P=2\ell+1$ that computes $\DISJ_D$ with
error $1/4$, so $(p+1)(2\ell+1)\ge\alpha_0D$ by \cref{lem:klauck}. Polynomially many instances of \cref{lem:magap} of
dimension $n^{o(1)}$ therefore force $D=o(\log^2n)$, and Williams' instances with $D=\lceil(2\log n)^{c_0}\rceil$ reach polynomially many
instances of dimension $n^{o(1)}$ through this construction only if $c_0<2$.
\end{remark}

\subsection{A barrier for the bounded-entry threshold}\label{sec:barrier}

The reductions of \cref{thm:ldovlb,thm:curve,thm:cnfseth,thm:belowtwo}, and the reduction of~\cite{AS23}, which
composes Rubinstein's reduction from $\OV$ to approximate nearest neighbor with~\cite[Lemma~4.7]{AS23}, map each
vector separately to at most $2^p$ query or key vectors, one for each value of an index that the reduction
enumerates, and separate orthogonal from non-orthogonal pairs by a gap in the logits. We call such a map a gap
embedding.

\begin{definition}[Gap embedding]\label[definition]{def:gapemb}
Let $D,p\ge0$ and $d\ge1$ be integers and $\Delta>0$. A \emph{$(D,p,d,\Delta)$-gap embedding} consists of maps
$q,k:\{0,1\}^p\times\{0,1\}^D\to\R^d$ and $h:\{0,1\}^p\times\{0,1\}^D\to\R$ such that for all
$a,b\in\{0,1\}^D$:
\begin{enumerate}[label=(G\arabic*)]
\item if $\ip ab=0$, then $\ip{q(\mu,a)}{k(\mu,b)}\ge h(\mu,a)$ for some $\mu$;
\item if $\ip ab\ge1$, then $\ip{q(\mu,a)}{k(\mu,b)}\le h(\mu,a)-\Delta$ for all $\mu$.
\end{enumerate}
Its \emph{scale} is $\sigma=\max_{\mu,a}\|q(\mu,a)\|_2\cdot\max_{\mu,b}\|k(\mu,b)\|_2$.
\end{definition}

Reductions that make copies of the queries and of the keys independently are the special case in which the
index is a pair $\mu=(\mu_1,\mu_2)$, $q$ depends only on $\mu_1$ and $k$ only on $\mu_2$. The scale bounds every
logit, by the Cauchy--Schwarz inequality, and it is at most $d\cdot\max|q(\mu,a)_t|\cdot\max|k(\mu,b)_t|$; in the
normalization $\exp(QK^\top/d)$ with entries in $[-B,B]$ it is at most $B^2$. Building attention instances from a gap
embedding multiplies the number of queries and keys, or the number of attention calls, by at most $2^p$, and in the
product case by $2^{p_1}$ and $2^{p_2}$ with $p_1+p_2=p$; so subpolynomial blowup means $p=o(\log n)$ and polynomial
blowup means $p=O(\log n)$. The reductions of \cref{thm:ldovlb,thm:cnfseth,thm:belowtwo} and of~\cite{HAPTP26}, at
constant precision, have $\Delta\ge\ln n-O(1)$, because the keys above the threshold must outweigh the others; those
of \cref{thm:curve} have $\Delta\ge\alpha\ln n$, and the reduction of~\cite[Lemma~4.7]{AS23}, at precision $n^{-C_a}$, has
$e^{\Delta}>4n$, so that the $n$ far keys together stay below one near key. The counting reductions of
\cref{thm:parity} and~\cite[Theorem~5.7]{GHSXY25}, read with negated queries, have $\Delta=\ln(1+1/r)$ and are not
covered by the corollary below. The next theorem shows that a gap embedding with small scale is an efficient
Merlin--Arthur protocol for disjointness, so Klauck's lower bound~\cite{Kla03} applies.

\begin{restatable}[Barrier]{theorem}{thmbarrier}\label{thm:barrier}
There is an absolute constant $\alpha_2>0$ such that every $(D,p,d,\Delta)$-gap embedding with $D\ge1$ and
scale $\sigma$ satisfies $\Gamma=\sigma/\Delta\ge1/2$ and
\[
\Gamma^2\log(2+\Gamma)\ \ge\ \alpha_2\,\frac{D}{p+1}.
\]
\end{restatable}

In the protocol, Merlin names the copy $\mu$, and the players estimate $\ip{q(\mu,a)}{k(\mu,b)}$ from
$O(\Gamma^2)$ random-sign projections of $k(\mu,b)$, each sent with $O(\log(2+\Gamma))$ bits; the dimension $d$ does not
enter. \Cref{app:barrier} gives the proof.

\begin{corollary}\label[corollary]{cor:barrier}
Let $c_0>1$, $\delta_0>0$ and $D=\lceil(2\log n)^{c_0}\rceil$. For all large $n$, every $(D,p,d,\Delta)$-gap embedding with
$p=O(\log n)$ and $\Delta\ge\delta_0\ln n$ has scale $\sigma\ge\delta_0(\log n)^{(1+c_0)/2}/O(\sqrt{\log\log n})$, where the
$O$ depends on $c_0$ and on the constant in $p=O(\log n)$. If every copy $\mu$ is written in the normalization
of~\cite{AS23} with entries in $[-B,B]$, then $B\ge(\delta_0)^{1/2}(\log n)^{(1+c_0)/4}/O((\log\log n)^{1/4})$.
\end{corollary}

\begin{proof}
\Cref{thm:barrier} gives $\Gamma^2\log(2+\Gamma)\ge\alpha_2D/(p+1)=\Omega((\log n)^{c_0-1})$. If $\Gamma\ge(\log n)^{c_0}$
the claim holds; otherwise $\log(2+\Gamma)=O(\log\log n)$, so $\Gamma=\Omega((\log n)^{(c_0-1)/2}/\sqrt{\log\log n})$ and
$\sigma=\Gamma\Delta\ge\delta_0\Gamma\ln n$. For the entries, multiplying $q(\mu,\cdot)$ by $c_\mu>0$ and $k(\mu,\cdot)$ by
$1/c_\mu$ changes neither the logits nor (G1) and (G2), so the bound holds for the rescaled embedding; choosing
$c_\mu$ to equalize $\max_a\|q(\mu,a)\|_2$ and $\max_b\|k(\mu,b)\|_2$ makes its scale equal to the largest product of these
two maxima over $\mu$, which is at most $B^2$ in that normalization.
\end{proof}

\paragraph{The spread and the entry bound come apart.}
\Cref{thm:belowtwo,cor:barrier} together say that after the refutation the two forms of the threshold have
different bases. In terms of the spread, hardness at $(1+\theta)\ln n$ follows, in dimension $n^{o(1)}$, from
$\mathrm{CNF\text{-}SETH}_{c_0}$ for any $c_0<2$. In terms of the entry bound, gap embeddings with polynomial
blowup and gap $\Delta=\Omega(\log n)$ cannot derive the threshold $B=\Theta(\sqrt{\log n})$ of~\cite{AS23} from $\OV$
in dimension $(\log n)^{c_0}$ for any $c_0>1$: they need $B\ge(\log n)^{(1+c_0)/4-o(1)}$. The instances of
\cref{thm:belowtwo} are consistent with this. They reach spread $(1+\theta)\ln n$ through vectors with up to
$2^{O(s\log s)}$ nonzero coordinates, so their logits stay below $(1+\theta)\ln n$ while their scale, which
\cref{thm:barrier} bounds from below, is not limited by the spread. At $D=O(\log n)$ nothing is lost: \cref{rem:entries} attains scale $O(\log n)$. By
\cref{thm:barrier}, a gap embedding of $\OV$ in dimension $D$ with $p=O(\log n)$, $\Delta=\Theta(\log n)$ and scale
$O(\log n)$ exists only if $D=O(\log n)$. So for gap embeddings, the entry form of the threshold needs $\OV$ to be
hard in dimension $O(\log n)$, which is \cref{hyp:ldov}. The barrier constrains the scale, not the spread, and it
does not cover counting reductions with a small gap, adaptive reductions, or reductions from satisfiability that
do not pass through $\OV$.

\section{Which attention lower bounds survive}\label{sec:ledger}

Every SETH-based lower bound in \cref{tab:ledger,tab:ledger2} reduces from $\OV$, from $k$-OV, or from a gap
problem built on them. Its basis after the refutation is determined by the dimension the reduction needs
and by whether it needs a gap. Three cases cover every reduction from $\OV$ or $k$-OV in the tables.
\begin{enumerate}[label=(\Alph*)]
\item \emph{Reductions that need $\OV$ in dimension $\Theta(\log n)$.} Reductions through Rubinstein's approximate
nearest neighbor~\cite{Rub18}, the distributed PCP of~\cite{ARW17}, or Chen's dimensionality
reduction~\cite{Che18} must enumerate Merlin's proofs or Chen's residues, and stay subquadratic only from $\OV$
in dimension $c\log n$; the counting reduction of~\cite[Theorem~5.7]{GHSXY25} needs precision $2^{-\Theta(d)}$; and
some reductions, such as that of~\cite[Theorem~4.7]{SXY26}, start from $\OV$ in dimension $c\log n$ directly.
They now rest on LDOV alone.
\item \emph{The same for $k$ parties.} They rest on low-dimensional $k$-OV, which implies LDOV and which no open
hypothesis about satisfiability is known to imply.
\item \emph{Exact embeddings.} Reductions from exact $\OV$ or $k$-OV that preserve the dimension up to a
polynomial factor survive under CNF-SETH, in dimension $(\log n)^{O(1)}$ and with whatever precision the
embedding needs there (\cref{thm:cnfseth}).
\end{enumerate}
Groups (D) and (E) of \cref{tab:ledger2} collect the bounds based on other hypotheses. The statements in the
second column are as published, under SETH unless noted; the precision is additive unless noted, and $B$ is
the entry bound in the normalization used by each paper.

\begin{table}[p]
\centering\footnotesize
\begin{tabular}{@{}L{3.6cm}L{4.9cm}L{6.1cm}@{}}
\toprule
Result & Published statement & Route and status after the refutation\\
\midrule
\multicolumn{3}{@{}l}{\emph{(A) $\OV$ in dimension $\Theta(\log n)$: LDOV only}}\\
\cite[Thm.~4.6]{AS23} & attention, $d=C\log n$, $B=C_B\sqrt{\log n}$, precision $n^{-C_a}$ & Rubinstein's gap ANN; LDOV.
Constant precision and the exact constant in the spread: \cref{thm:ldovlb,cor:exponent}\\
\cite[Thm.~5.5]{AS24grad}, \cite[Thm.~5.1]{HSKSL25} & gradient, and LoRA gradients, $d=O(\log n)$,
$B=O(\sqrt{\log n}\,g(n))$ for any $g(n)=\omega(1)$ with $g(n)=o(\log n)$, precision $O(\log^{-4}n)$ & reduce from
the instance of \cite[Lemma~4.7]{AS23}, the LoRA bound through~\cite{AS24grad}; LDOV\\
\cite[Thms.~3.7, 4.1, 5.1]{HAPTP26} & every nontrivial constant precision; with KV-cache preprocessing; finding heavy keys;
$d=C\log n$, $B=C\sqrt{\log n}$ & Rubinstein's gap closest pair; LDOV\\
\cite[Thm.~5.4]{GHSXY25} & $d=2^{\Theta(\log^*n)}$, $B=\poly(n)$, constant precision & Chen's dimensionality reduction,
which needs $n^{o(1)}$ instances and hence $\OV$ in dimension $c\log n$; LDOV\\
\cite[Thm.~5.7]{GHSXY25} & $d=C\log n$, $B=\ln2$, precision $n^{-C}$ & parity of $\sum_b2^{\ip ab}$; LDOV. In dimension
$(\log n)^C$ the same argument needs precision $2^{-\Theta((\log n)^C)}$; \cref{thm:parity} generalizes it\\
\cite[Thms.~1.2, 1.3]{AY25} & most similar documents: monochromatic with $\ell=n^{c/\log\log n}$, bichromatic with
$\ell=c\log n$ & additive approximate Max-IP~\cite{Che18}; LDOV\\
\cite[Thms.~1.6, 1.8]{AG24} & Gaussian and Student KDE in dimension $o(\log n)$ & Chen's dimensionality reduction; LDOV\\
\cite[Prop.~1.8]{AA22} & batch Gaussian KDE, dimension $\alpha\log n$, error $n^{-\beta}$, squared diameter $O(\log n)$ &
approximate Hamming nearest neighbor~\cite{Rub18}; LDOV\\
\cite[Cors.~5.28, 5.30, Prop.~5.31, Thms.~8.2, 8.6]{ACSS20} & kernel matrix--vector products, sparsification and
Laplacian solving in dimension $c^{\log^*n}$ & Chen's dimensionality reduction; LDOV\\
\cite[Thm.~2.1]{HLSL24}, \cite[Thm.~3.1]{HWGLSL25}, \cite[Prop.~4.1]{HWSL24},
\cite[Thm.~4.5]{KLLSSS25}, \cite[Thm.~1.4]{AS25rope}, \cite[Thm.~6.1]{CHLSS24} & modern Hopfield
models, prompt tuning, diffusion transformers, visual autoregressive models, RoPE attention and its training, at
$d=O(\log n)$ and $B=\Theta(\sqrt{\log n})$ ($B=\omega(\sqrt{\log n})$ in~\cite{CHLSS24}) & special cases of \cite{AS23}
or \cite{AS24grad}, or Rubinstein directly; LDOV\\
\cite[Thm.~3.3]{SSWZ23} & low-rank approximation of $f(UV)$ & approximate Max-IP of~\cite{CW19}; LDOV\\
\cite[Thm.~4.7]{SXY26} & integer $\OV$ with $O(\log n)$-bit entries in every constructible dimension $D(n)=\omega(1)$,
that is, $D(n)$ computable in time $n^{o(1)}$ & from $\OV$ in dimension $c\log n$; LDOV\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{(B) Low-dimensional $k$-OV only}}\\
\cite[Thm.~B.2]{AS24tensor} & tensor attention, $n^{3-o(1)}$, $d=C\log n$, $B=\Theta((\log n)^{1/3})$ & three-party gap
Max-IP; low-dimensional $3$-OV\\
\cite[Thm.~5.3]{CLSS24} & tensor attention gradients & from~\cite{AS24tensor}; low-dimensional $3$-OV\\
\cite[Thm.~E.3(1)]{CPA26} & poly-attention of degree $k$, $n^{k-o(1)}$, $B=\Omega((\log n)^{1/k})$ & gap $k$-IP in dimension
$c\log n$; low-dimensional $k$-OV\\
\bottomrule
\end{tabular}
\caption{SETH-based lower bounds for attention and related kernels that need low-dimensional $\OV$ or $k$-OV, and
their basis after October 2026.}
\label{tab:ledger}
\end{table}

\begin{table}[p]
\centering\footnotesize
\begin{tabular}{@{}L{3.6cm}L{4.9cm}L{6.1cm}@{}}
\toprule
Result & Published statement & Route and status after the refutation\\
\midrule
\multicolumn{3}{@{}l}{\emph{(C) Exact embeddings: CNF-SETH in dimension $(\log n)^{O(1)}$}}\\
\cite[Section~4 and appendix]{KWH23} & self-attention, $d=\omega(\log n)$, exact, multiplicative or additive error &
exact $\OV$, dimension $\Theta(d)$; under CNF-SETH at $d=(\log n)^C$. The additive versions need precision
$e^{-\Theta(d\log n+d^2)}$\\
\cite[Lemmas~5.1, 5.6]{GHSXY25} & $\OV$ in dimension $d$ reduces to attention with $B=O(\sqrt{\log n})$, constant precision &
exact $\OV$; under CNF-SETH at $d=(\log n)^C$ (\cref{thm:cnfseth})\\
\cite[Thms.~3.1, 3.4]{SXYY26} & with $L,H=\poly(N)$, computing $L$ layers of $H$ heads to additive error $1/(10N)$ needs
time $LHN^{2-o(1)}$ (Thm.~3.1); a transformer with linear-time embedding and MLP maps that computes $3$-OV needs
$LHm=N^{1-o(1)}$ (Thm.~3.4); $m=\Theta(\log N)$, under the $3$-OV hypothesis & exact unbalanced $3$-OV, $m=2d+2$; under
CNF-SETH at $m=(\log N)^C$\\
\cite[Thm.~1.1]{AY25} & least similar documents, $\ell=c\log n$ & exact $\OV$; under CNF-SETH at $\ell=(\log n)^C$\\
\cite[Thms.~3.2, 3.3]{AG24} & KDE for a kernel $f$ in dimension $m>C\log n$ at precision $(3n\tau(M))^{-1}$, where
$\tau(M)=\|M^{-1}\|_{\infty\to\infty}$ for the $m\times m$ counting matrix $M$ of $f$ & exact closest pair; under CNF-SETH
at $m=(\log n)^C$, at the same precision\\
\cite[Thms.~3.1, 3.2, 4.3]{SSWZ23} & low-rank approximation of $f(UV)$ (Thms.~3.1, 3.2) and computing $f(UV)z$
(Thm.~4.3) & exact $\OV$; under CNF-SETH at $r=(\log n)^C$\\
\cite[Thms.~4, 6, 8]{BIS17} & kernel SVM, kernel ridge regression and kernel PCA with the Gaussian kernel,
$d=\omega(\log n)$, multiplicative error $1+\exp(-\omega(\log^2n))$; additive error $\exp(-\omega(\log^2n))$ in the proofs of
the full version & exact bichromatic Hamming closest pair, to which $\OV$ reduces in
the same dimension~\cite[Thm.~1.4]{AW15}; under CNF-SETH at $d=(\log n)^C$, with additive error $e^{-\Omega(d\log n)}$\\
\cite[Thms.~5.14, 5.15]{ACSS20} & kernel matrix--vector products for $f(\|x-y\|^2)$ in dimension $d$ on $1.01^d$ points,
error $(\kappa(d+1))^{O(d^4)}$ & exact bichromatic Hamming nearest neighbors (Lemma~5.25); under CNF-SETH at
$d=(\log n)^C$\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{(D) Refuted bases}}\\
\cite[Lemmas~1.4, 5.5, 5.9]{vBSZ24} & dynamic attention, hinted matrix--vector conjecture & refuted by~\cite{AVW26}
for $\tau<\tau_*$, where $\tau_*=\ln4/(5\ln10)=0.12041\ldots$, and not refuted by it for $\tau\ge\tau_*$; \cite[Section~5.4]{AVW26}
discusses this bound\\
\cite[Thms.~E.3(2),(3), C.10]{CPA26} & poly-attention and Strassen attention under the Sparse Max-$k$SAT and
Max-$2$SAT hypotheses &
both hypotheses are false~\cite[Corollaries~4.4 and~4.5]{Li26}; no replacement known\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{(E) Not about satisfiability}}\\
\cite[Thm.~5.5]{GHSXY25} & $d=\poly(n)$ needs $T_{\mathrm{MUL}}(n,d,n)^{1-o(1)}$ & generalized high-dimensional $\OV$
hypothesis; unaffected\\
\cite[Thm.~5.1]{SXYY26}, \cite[Thm.~1.4]{AY25} & arithmetic-circuit lower bound; representational results & unconditional\\
\bottomrule
\end{tabular}
\caption{Lower bounds for attention and related kernels from exact embeddings and from other hypotheses, and their
basis after October 2026.}
\label{tab:ledger2}
\end{table}

\paragraph{Two observations.}
First, no result in the regime of the threshold, head dimension $\Theta(\log n)$ and logits of order $\log n$,
survives under a hypothesis about satisfiability: all of group (A) needs $\OV$ in dimension $\Theta(\log n)$, through
the gap machinery, through precision $2^{-\Theta(d)}$ for~\cite[Theorem~5.7]{GHSXY25}, or by starting from $\OV$ in
dimension $c\log n$, as~\cite[Theorem~4.7]{SXY26} does, and every exact embedding in group (C) pays with
polylogarithmic dimension, larger logits or superpolynomially small precision.
\Cref{thm:belowtwo} reaches the threshold spread $(1+\theta)\ln n$ at constant precision from satisfiability, at the
price of clause exponent below $2$ and dimension $n^{o(1)}$. Second, the refutation of the Sparse Max-SAT
Hypotheses~\cite[Corollaries~4.4 and~4.5]{Li26} removes the basis of the Max-SAT-based bounds for poly-attention and
Strassen attention in~\cite{CPA26}; the SETH-based part of that paper moves to group (B). Together with the
refutation of the hinted matrix--vector conjectures~\cite{AVW26}, these are the attention lower bounds whose
hypotheses are now false (for~\cite{vBSZ24}, in the range $\tau<\tau_*$) rather than unsupported.

\clearpage

\section{Related work and open problems}\label{sec:outlook}

\paragraph{Fine-grained complexity of attention.}
Keles, Wijewardena and Hegde~\cite{KWH23} gave the first SETH-based quadratic lower bounds for
self-attention, for $d=\omega(\log n)$. Alman and Song~\cite{AS23} found the bounded-entry threshold and the
polynomial-method algorithm, building on the Gaussian kernel density bounds of Aggarwal and
Alman~\cite{AA22} and the linear algebra on geometric graphs of Alman, Chu, Schild and Song~\cite{ACSS20}. The
threshold was extended to gradients~\cite{AS24grad} and to tensor attention~\cite{AS24tensor}. Gupta, Huang,
Saha, Xu and Ye~\cite{GHSXY25} gave an $\tilde O(n^{2-1/d}\polylog(B/\eps))$ algorithm for constant $d$ and showed
hardness for $d=2^{\Theta(\log^*n)}$ with large entries, through Chen's dimensionality
reduction~\cite{Che18}. Haverbeck et al.~\cite{HAPTP26} extended the bounded-entry lower bound to every nontrivial
constant precision, to algorithms that preprocess the KV cache, and to finding the keys that carry most of the
weight. Alman and Yu~\cite{AY25} proved lower bounds for subquadratic alternatives to attention, Chakrabarti,
Pitassi and Alman~\cite{CPA26} for higher-order attention, and Saha, Xu, Ye and Yu~\cite{SXYY26} for
multi-head and multi-layer transformers. Most of these lower bounds are stated under SETH; \cref{sec:ledger}
records the hypothesis of each and its current basis. Sampling-based approximations, such as
KDEformer~\cite{ZHDK23} and HyperAttention~\cite{HJKMWZ24}, come with guarantees in terms of column norms of the
attention matrix and stable ranks; \cref{thm:sampling} is the simplest guarantee of this kind, and under LDOV,
\cref{cor:exponent} shows that its exponent is optimal in terms of the spread. Hashing-based estimators beat uniform
sampling for Gaussian kernel density estimation to relative precision $\eps$. Let $\mu=\frac1n\sum_je^{-a\|q-k_j\|^2}$ be
the density at the query. Uniform sampling needs $O(\mu^{-1}\eps^{-2})$ samples per query. The query time
of~\cite{CS17} is $\mu^{-1/2}\eps^{-2}$ times a factor that grows with the diameter of the data, and that
of~\cite{CKNS20} is $\mu^{-0.173-o(1)}\eps^{-2}$ for $\mu=n^{-\Theta(1)}$ and $\eps\ge1/\polylog n$. This
density changes under transformations that leave attention unchanged: appending to every key a coordinate that
brings all keys to a common norm $R$, and a zero coordinate to every query, keeps every logit, makes the softmax
weights proportional to $e^{-\|q-k_j\|^2/2}$, and drives $\mu$ to $0$ as $R$ grows. So guarantees in terms of $\mu$ give
no bound in terms of the spread, and in terms of the spread uniform sampling cannot be improved by a polynomial
factor under LDOV.

\paragraph{Hardness of approximation in P.}
The gap instances behind \cref{thm:ldovlb} come from the distributed PCP framework of Abboud, Rubinstein and
Williams~\cite{ARW17}, made efficient by Rubinstein~\cite{Rub18} with algebraic-geometry codes; Chen~\cite{Che18}
characterized the approximability of Max-IP and connected exact Max-IP to NP$\cdot$UPP protocols, and Chen and
Williams~\cite{CW19} showed that many approximate problems in dimension $O(\log n)$ are equivalent to
$\OV$. These works turn communication protocols into reductions. \Cref{thm:barrier} goes the other way, from
reductions to protocols, and uses the lower bound of Klauck~\cite{Kla03} to limit what gap embeddings can
achieve. The non-reducibility results of Carmosino et al.~\cite{CGIMPS16} assume NSETH, which implies SETH and is
therefore false. \Cref{thm:barrier} is unconditional and covers every gap embedding, including the reduction
of~\cite{AS23} and those of \cref{thm:ldovlb,thm:curve,thm:cnfseth,thm:belowtwo}.

\paragraph{After the refutation.}
The ledger of~\cite[Section~6]{Li26} sorts the conditional lower bounds of learning theory by the
hypothesis that survives; this paper carries out the attention row of that ledger. Alman and Vassilevska
Williams~\cite{AVW26} refuted the 3SUM and APSP hypotheses in the same month, so bounds based on them need new
bases too. LDOV and $\mathrm{CNF\text{-}SETH}_{c_0}$ have different support. No open hypothesis about satisfiability is
known to imply LDOV; what supports it is the lack of algorithms, since the best algorithm for $\OV$ in dimension $c\log n$
takes time $n^{2-1/O(\log c)}$~\cite{AWY15,CW16}, and the equivalence of many approximate problems in dimension
$O(\log n)$ with $\OV$~\cite{CW19}, which makes LDOV the common basis of all of them. $\mathrm{CNF\text{-}SETH}_{c_0}$ for
$c_0\in(1,2)$ is a statement about satisfiability, and the algorithms that refuted ETH do not reach it
(\cref{sec:below-two}).

\paragraph{Open problems.}

\begin{problem}[Dimension at polynomial precision]\label[problem]{prob:dimension}
In dimension $(\log n)^C$ with $C>1$ and at precision $n^{-\beta}$ with $\beta>1$, \cref{cor:parity}(b) gives hardness at
spread $O(\log n/\log\log n)$ under LDOV, while \cref{prop:polyhigh} handles spread $(\log n)^{1-a}$ with $O(n^{1+\eta})$
operations only for $a\in(4(\beta+5)(C-1)/\eta,1]$, and nothing for $C\ge1+\eta/(4(\beta+5))$. Where is the threshold? And at precision
$n^{-1+\delta}$, coarser than the $1/n$ that counting needs, does dimension still move it?
\end{problem}

\begin{problem}[The clause exponent]\label[problem]{prob:clause}
Is $\mathrm{CNF\text{-}SETH}_{c_0}$ plausible for some $c_0\in(1,2)$? An algorithm for CNF-SAT with $N^{1+\delta}$
clauses in time $2^{(1-\Omega(1))N}$ for every $\delta>0$ would refute the hypothesis of \cref{thm:belowtwo} for every
$c_0<2$, and the threshold would again rest on LDOV alone; hardness would make it a consequence of
satisfiability.
\end{problem}

\begin{problem}[Spread-efficient embeddings]\label[problem]{prob:spread}
\Cref{thm:barrier} bounds the scale of gap embeddings, not their spread. Is there a gap embedding of
$\OV_{n,D}$ with $D=(2\log n)^2$, at most $n^{o(1)}$ copies and dimension $(\log n)^{O(1)}$, in which all logits of a
query lie within $(1+o(1))\Delta$ of each other? Such an embedding would give hardness at spread $(1+o(1))\ln n$ from
$\mathrm{CNF\text{-}SETH}_2$ in polylogarithmic dimension. By \cref{rem:forced} it cannot come from the
construction of \cref{lem:magap}. Without copies it would be a low-rank approximation of the disjointness matrix;
with copies, a Merlin--Arthur analogue of approximate rank is needed.
\end{problem}

\begin{problem}[Lower-order terms and small dimension]\label[problem]{prob:band}
Under LDOV, at constant precision the exponent at spread $\kappa\ln n$ is $1+\min\{\kappa,1\}$ (\cref{cor:exponent}), but
the lower bound loses a factor $n^{\gamma}$ and needs dimension $C\log n$ with $C\to\infty$ as $\gamma\to0$. Is the cost
$n\,e^{\Spread}(\log n)^{O(1)}$ for every $\Spread\le\ln n$? And what is the exponent in dimension $C\log n$ for a fixed $C$,
where \cref{thm:ldovlb} gives hardness only at spread $(1+C^{-\Omega_\gamma(1)})\ln n$?
\end{problem}

\begin{problem}[Gradients]\label[problem]{prob:gradient}
Does the gradient of the attention loss have the same constant-precision threshold $\ln n$? The reduction
of~\cite{AS24grad} reads the attention output through the squared Frobenius norm of the whole output matrix, a
sum over all rows, so the outputs of a NO instance must be $O(n^{-1/2})$, which raises the spread needed by the
gadget of \cref{thm:ldovlb}.
\end{problem}

\newcommand{\etalchar}[1]{$^{#1}$}

\clearpage
\appendix
\crefalias{section}{appendix}
\crefalias{subsection}{appendix}
\section{Roadmap of the appendix}\label{app:roadmap}

The appendix proves the results of the main text, in the order of the sections, and its subsections follow those of
the body. Eight short results are proved where they are stated: Corollaries~\ref{cor:sampling}, \ref{cor:exponent},
\ref{cor:parity}, \ref{cor:precision} and~\ref{cor:barrier} and Remarks~\ref{rem:pm}, \ref{rem:entries2}
and~\ref{rem:forced}. \Cref{fig:dependency} shows how the results depend on each other.

\Cref{app:threshold} starts with \cref{lem:perturb}, which bounds how far a small change of the logits moves an
output. \Cref{app:sampling} analyzes uniform sampling with Bernstein's inequality (\cref{thm:sampling}).
\Cref{app:ldov-lb} builds attention instances with a dummy key from the gap instances of \cref{fact:chen} and proves
hardness above the threshold (\cref{thm:ldovlb}). \Cref{rem:entries} writes these instances in the normalization
of~\cite{AS23}, and \cref{cor:additive} repeats the proof with the gap $\tau=\lceil\log n\rceil$, which reaches spread
$\ln n+O(1)$ in polylogarithmic dimension. \Cref{app:curve} proves hardness below the threshold (\cref{thm:curve}): it
applies the same gadget to a group of keys and copies every key, which leaves the outputs and the spread unchanged.
\Cref{cor:exponent} combines the two sides, and this gives \cref{thm:A}.

\Cref{app:parity} proves the precision lower bound (\cref{thm:parity}): attention at high precision reveals the number
of orthogonal partners modulo $r+1$, where intersections are counted over blocks of coordinates. \Cref{app:polymethod}
proves the polynomial method with the dependence on the precision and on the spread made explicit (\cref{thm:poly}),
and \cref{app:dimension} carries that proof over to higher dimension (\cref{prop:polyhigh}).
\Cref{cor:parity} chooses the parameters, and with \cref{cor:precision} this gives \cref{thm:B}.

\Cref{app:sat} starts with the proof of Williams' reduction (\cref{fact:williams}). \Cref{app:cnfseth} combines it with
an exact embedding (\cref{thm:cnfseth}). \Cref{app:below-two} turns Rubinstein's protocol (\cref{fact:rub}) into gap
instances (\cref{lem:magap}) and places them in the attention instance from the proof of \cref{thm:ldovlb}. This proves
\cref{thm:belowtwo} under $\mathrm{CNF\text{-}SETH}_{c_0}$, without \cref{hyp:ldov}. These two results give
\cref{thm:C}. \Cref{app:barrier} derives Klauck's tradeoff between the proof length and the communication
(\cref{lem:klauck}) from Razborov's corruption bound (\cref{fact:razborov}). \Cref{thm:barrier} then turns a gap
embedding into a Merlin--Arthur protocol for disjointness through random-sign projections, and with \cref{cor:barrier}
this gives \cref{thm:D}. \Cref{rem:forced} combines \cref{lem:magap} with \cref{lem:klauck} to show that the exponent $2$ in
\cref{thm:belowtwo} is a limit of the reduction.

\paragraph{How to read the proofs.}
We write the proofs in the structured style of Lamport~\cite{Lam95,Lam12}. A proof is a list of numbered steps, and
$\pflab{k}{j}$ is the $j$-th step at level $k$. Each step states a claim, and a proof of the claim follows it. This proof
is a short paragraph or a list of steps at the next level. The last step of each list, \textsc{q.e.d.}, proves the goal
of the list from the earlier steps. \textsc{Assume} and \textsc{Prove} state the hypothesis and the goal of a step, and
\textsc{Let} introduces a symbol. A reader who wants only the main idea can read the level-1 steps and skip their
proofs. Each restated result keeps its number from the main text.

\begin{figure}[!t]
\centering
\newcommand{\res}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\begin{tikzpicture}[x=2.25cm,y=-1.12cm,font=\scriptsize,
    box/.style={align=center,rounded corners=2pt,inner sep=1.5pt,minimum width=2.04cm,minimum height=0.78cm,thin,draw=black!55},
    hyp/.style={box,fill=black!12},
    imp/.style={box,dashed},
    tool/.style={box},
    up/.style={box,fill=easy!22,draw=easy!85!black},
    low/.style={box,fill=hard!18,draw=hard!85!black},
    both/.style={box,left color=easy!22,right color=hard!18},
    bar/.style={box,fill=refcool!14,draw=refcool!85!black},
    head/.style={box,line width=1pt,draw=black},
    dep/.style={-stealth,thin,black!65},
    gadget/.style={dep,dashed}]
  \node[imp]  (factchen)      at (1,0)      {\res{Imp.\ Thm}{fact:chen}\\Chen};
  \node[hyp]  (hypldov)       at (2.95,0)   {\res{Hyp}{hyp:ldov}\\LDOV};
  \node[tool] (lemperturb)    at (3.95,0)   {\res{Lem}{lem:perturb}\\perturbation};
  \node[low]  (thmldovlb)     at (1,1.5)    {\res{Thm}{thm:ldovlb}\\above threshold};
  \node[low]  (thmcurve)      at (1,2.5)    {\res{Thm}{thm:curve}\\below threshold};
  \node[low]  (rempm)         at (1,3.5)    {\res{Rem}{rem:pm}\\values $\{-1,1\}$};
  \node[low]  (coradditive)   at (2.15,3.5) {\res{Cor}{cor:additive}\\additive version};
  \node[low]  (rementries)    at (3,2.35)   {\res{Rem}{rem:entries}\\entries};
  \node[up]   (thmsampling)   at (3.95,1.5) {\res{Prop}{thm:sampling}\\sampling};
  \node[up]   (corsampling)   at (3.95,3.9) {\res{Cor}{cor:sampling}\\spread $\kappa\ln n$};
  \node[both] (corexponent)   at (2.5,4.5)  {\res{Cor}{cor:exponent}\\the exponent};
  \node[head] (thmA)          at (2.5,5.5)  {\res{Theorem}{thm:A}};
  \node[low]  (thmparity)     at (5,1.5)    {\res{Thm}{thm:parity}\\mod $r+1$};
  \node[up]   (thmpoly)       at (6.4,1.5)  {\res{Prop}{thm:poly}\\polynomial method};
  \node[low]  (corparity)     at (5,2.6)    {\res{Cor}{cor:parity}\\parameter choices};
  \node[up]   (proppolyhigh)  at (7,2.6)    {\res{Prop}{prop:polyhigh}\\higher dimension};
  \node[low]  (rementriestwo) at (5,3.7)    {\res{Rem}{rem:entries2}\\bounded entries};
  \node[both] (corprecision)  at (6.2,3.7)  {\res{Cor}{cor:precision}\\precision decides};
  \node[head] (thmB)          at (5.6,5.5)  {\res{Theorem}{thm:B}};
  \node[hyp]  (hypcnfsethc)   at (1.15,6.75){\res{Hyp}{hyp:cnfsethc}\\CNF-SETH$_{c_0}$};
  \node[imp]  (factwilliams)  at (2.15,6.75){\res{Imp.\ Thm}{fact:williams}\\Williams};
  \node[hyp]  (hypcnfseth)    at (3.15,6.75){\res{Hyp}{hyp:cnfseth}\\CNF-SETH};
  \node[imp]  (factrub)       at (4.4,6.75) {\res{Imp.\ Thm}{fact:rub}\\Rubinstein};
  \node[imp]  (factrazborov)  at (5.7,6.75) {\res{Imp.\ Thm}{fact:razborov}\\Razborov};
  \node[low]  (thmcnfseth)    at (2.65,7.85){\res{Prop}{thm:cnfseth}\\exact embedding};
  \node[head] (thmCi)         at (3.7,7.85) {\hyperref[thm:C]{Theorem~\ref*{thm:C}(i)}};
  \node[low]  (thmbelowtwo)   at (1.65,8.95){\res{Thm}{thm:belowtwo}\\clause exponent $<2$};
  \node[low]  (lemmagap)      at (4.4,8.95) {\res{Lem}{lem:magap}\\gap instances};
  \node[head] (thmCii)        at (1.65,10.05){\hyperref[thm:C]{Theorem~\ref*{thm:C}(ii)}};
  \node[bar]  (remforced)     at (5,10.05)  {\res{Rem}{rem:forced}\\the exponent $2$};
  \node[bar]  (lemklauck)     at (5.7,7.85) {\res{Lem}{lem:klauck}\\Klauck's tradeoff};
  \node[bar]  (thmbarrier)    at (7,7.85)   {\res{Thm}{thm:barrier}\\barrier};
  \node[bar]  (corbarrier)    at (7,8.95)   {\res{Cor}{cor:barrier}\\entry bound};
  \node[head] (thmD)          at (7,10.05)  {\res{Theorem}{thm:D}};
  \draw[dep] (factchen) -- (thmldovlb);
  \draw[dep] (hypldov) -- (thmldovlb);
  \draw[dep] (hypldov) -- (thmparity);
  \draw[dep] (lemperturb) -- (thmsampling);
  \draw[dep] (lemperturb) -- (thmparity);
  \draw[dep] (lemperturb.east) -- (thmpoly.north);
  \draw[dep] (thmldovlb) -- (thmcurve);
  \draw[dep] (thmldovlb.south east) -- (coradditive.north);
  \draw[dep] (thmldovlb.east) -- (rementries.north west);
  \draw[dep] (thmcurve) -- (rempm);
  \draw[dep] (rempm) -- (corexponent);
  \draw[dep] (thmsampling) -- (corsampling);
  \draw[dep] (corsampling) -- (corexponent);
  \draw[dep] (corexponent) -- (thmA);
  \draw[dep] (rementries.east) -- (rementriestwo.north west);
  \draw[dep] (thmparity) -- (corparity);
  \draw[dep] (corparity) -- (rementriestwo);
  \draw[dep] (corparity) -- (corprecision);
  \draw[dep] (thmpoly) -- (corprecision);
  \draw[dep] (thmpoly) -- (proppolyhigh);
  \draw[dep] (rementriestwo) -- (thmB);
  \draw[dep] (corprecision) -- (thmB);
  \draw[dep] (hypcnfsethc) -- (thmbelowtwo);
  \draw[dep] (factwilliams) -- (thmbelowtwo);
  \draw[dep] (factwilliams) -- (thmcnfseth);
  \draw[dep] (hypcnfseth) -- (thmcnfseth);
  \draw[dep] (thmcnfseth) -- (thmCi);
  \draw[dep] (factrub) -- (lemmagap);
  \draw[dep] (lemmagap) -- (thmbelowtwo);
  \draw[dep] (lemmagap) -- (remforced);
  \draw[dep] (thmbelowtwo) -- (thmCii);
  \draw[dep] (factrazborov) -- (lemklauck);
  \draw[dep] (lemklauck) -- (thmbarrier);
  \draw[dep] (lemklauck) -- (remforced);
  \draw[dep] (thmbarrier) -- (corbarrier);
  \draw[dep] (corbarrier) -- (thmD);
  \draw[gadget,rounded corners=5pt] (thmldovlb.west) -- ++(-0.42cm,0) |- (thmbelowtwo.west);
\end{tikzpicture}
\caption{Dependencies between the results. An arrow from $X$ to $Y$ means that the proof of $Y$ uses $X$; arrows implied
by a longer path are omitted. The arrow into \cref{thm:belowtwo} is dashed because its proof reuses the attention instance
from the proof of \cref{thm:ldovlb}, not the statement, so it does not need \cref{hyp:ldov}. Gray boxes are hypotheses,
dashed boxes imported theorems and thick boxes the theorems of the introduction. Green marks upper bounds, orange lower
bounds and blue the barrier; a box with both green and orange states both bounds. \Cref{rem:pm} also applies to
\cref{thm:ldovlb,cor:additive,thm:belowtwo}, which gives \cref{thm:C}(ii) at every nontrivial constant precision; only its
use in \cref{cor:exponent} is drawn.}
\label{fig:dependency}
\end{figure}
\newpage

\section{Proofs for Sections~\ref{sec:prelim} and~\ref{sec:threshold}}\label{app:threshold}

\lemperturb*

\begin{proof}
\begin{steps}
\step{1}{1} For every $j$, $e^{-2\eta}\pi_{ij}\le\pi'_{ij}\le e^{2\eta}\pi_{ij}$.
\pf The numerator $e^{\ell'_{ij}}$ lies in $[e^{-\eta}e^{\ell_{ij}},e^{\eta}e^{\ell_{ij}}]$, and so does the
denominator $\sum_{j'}e^{\ell'_{ij'}}$ relative to $\sum_{j'}e^{\ell_{ij'}}$.
\step{1}{2} $\sum_j|\pi'_{ij}-\pi_{ij}|\le e^{2\eta}-1$.
\pf By \sref{1}{1}, $|\pi'_{ij}-\pi_{ij}|\le\max\{e^{2\eta}-1,1-e^{-2\eta}\}\pi_{ij}=(e^{2\eta}-1)\pi_{ij}$, and
$\sum_j\pi_{ij}=1$.
\qedstep{1}{3}
\pf For every value coordinate $c$, $|o'_{ic}-o_{ic}|=|\sum_j(\pi'_{ij}-\pi_{ij})v_{jc}|\le\sum_j|\pi'_{ij}-\pi_{ij}|$,
because $|v_{jc}|\le1$. Apply \sref{1}{2}.
\end{steps}
\end{proof}

\subsection{Sampling}\label{app:sampling}

\thmsampling*

\begin{proof}
\begin{steps}
\step{1}{1} \Let $\eta=\eps/4$. Fix a query $i$, \Let $M=\max_j\ell_{ij}$, $w_j=e^{\ell_{ij}-M}\in(0,1]$,
$\mu=\frac1{n'}\sum_jw_j$ and $\nu_c=\frac1{n'}\sum_jw_jv_{jc}$ for each value coordinate $c$. Then
$o_{ic}=\nu_c/\mu$, $|\nu_c|\le\mu$ and $\mu\ge1/F$.
\pf $\pi_{ij}=w_j/(n'\mu)$, so $o_{ic}=\nu_c/\mu$, and $|\nu_c|\le\mu$ because $|v_{jc}|\le1$. Some $w_j$
equals $1$, so $F\ge n'\max_j\pi_{ij}=1/\mu$.
\step{1}{2} \Let the algorithm draw, for each query $i$ independently, indices $j_1,\dots,j_m$ uniformly
from $[n']$ with replacement, and output $\tilde o_{ic}=\sum_se^{\ell_{ij_s}}v_{j_sc}/\sum_se^{\ell_{ij_s}}$. It
uses $O(nm(d+d_v))$ operations, and in exact arithmetic $\tilde o_{ic}=\hat\nu_c/\hat\mu$ with
$\hat\mu=\frac1m\sum_sw_{j_s}$ and $\hat\nu_c=\frac1m\sum_sw_{j_s}v_{j_sc}$.
\pf Each query computes $m$ logits in $O(md)$ operations and two weighted sums in $O(md_v)$ operations.
Multiplying numerator and denominator by $e^{-M}$ does not change the ratio.
\step{1}{3} For fixed $i$ and $c$, each of the events $|\hat\mu-\mu|>\eta\mu$ and $|\hat\nu_c-\nu_c|>\eta\mu$
has probability at most $\delta/(n(1+d_v))$.
\begin{steps}
\step{2}{1} The summands $X_s=w_{j_s}$, respectively $X_s=w_{j_s}v_{j_sc}$, are independent, satisfy
$|X_s|\le1$, have mean $\mu$, respectively $\nu_c$, and variance at most $\mu$.
\pf $|X_s|\le w_{j_s}\le1$, so $X_s^2\le w_{j_s}^2\le w_{j_s}$ and $\mathrm{Var}(X_s)\le\mathbb E[w_{j_s}]=\mu$.
\step{2}{2} By Bernstein's inequality for independent variables with $|X_s-\mathbb EX_s|\le2$,
the probability that the empirical mean deviates by more than $t=\eta\mu$ is at most
$2\exp\bigl(-mt^2/(2\mu+4t/3)\bigr)\le2\exp(-3m\eta^2\mu/7)$.
\pf $mt^2/(2\mu+4t/3)=m\eta^2\mu/(2+4\eta/3)$ and $2+4\eta/3\le7/3$ because $\eta\le1/4$.
\qedstep{2}{3}
\pf By \sref{1}{1}, $\mu\ge1/F$, so the bound of \sref{2}{2} is at most $2\exp(-3m\eps^2/(112F))$, and
$m\ge40F\ln(2n(1+d_v)/\delta)/\eps^2$ makes it at most $\delta/(n(1+d_v))$, since $40>112/3$.
\end{steps}
\step{1}{4} With probability at least $1-\delta$, $|\hat\mu-\mu|\le\eta\mu$ and $|\hat\nu_c-\nu_c|\le\eta\mu$ for
all $i$ and $c$.
\pf A union bound over the $n(1+d_v)$ events of \sref{1}{3}.
\step{1}{5} On the event of \sref{1}{4}, $|\hat\nu_c/\hat\mu-\nu_c/\mu|\le2\eps/3$.
\pf $|\hat\nu_c/\hat\mu-\nu_c/\mu|\le|\hat\nu_c-\nu_c|/\hat\mu+(|\nu_c|/\mu)\,|\mu-\hat\mu|/\hat\mu\le
2\eta\mu/((1-\eta)\mu)$, using $|\nu_c|\le\mu$ and $\hat\mu\ge(1-\eta)\mu$. With $\eta=\eps/4\le1/4$ this is at
most $(\eps/2)(4/3)=2\eps/3$.
\step{1}{6} Evaluating the exponentials to relative precision $\eps/100$ changes $\tilde o_{ic}$ by at most
$\eps/3$.
\pf Compute the $m$ sampled logits to absolute error $\eps/1000$ and subtract their maximum before
exponentiating; then every weight lies in $(0,1]$, and every weight is computed to relative error at most
$e^{\eps/1000}(1+\eps/100)-1\le\eps/90$. The computed ratio is a weighted average of the same values with every
weight multiplied by a factor in $[1-\eps/90,1+\eps/90]$; as in \cref{lem:perturb}, this moves the average by
at most $(1+\eps/90)/(1-\eps/90)-1\le\eps/40$. If $m\ge n'$, the algorithm computes every output exactly instead,
with $O(nn'(d+d_v))\le O(nm(d+d_v))$ operations; so assume $m<n'$. The remaining $m$-term sums and the division are
carried out to relative precision $\eps/(1000m)$ per operation, on numbers of $O(\log(nm/\eps))=O(\log(nn'/\eps))$
bits. Every partial sum of the numerator is at most $\sum_sw_s$ in absolute value, because $|v_{j_sc}|\le1$, so the
numerator and the denominator are each computed within $(\eps/1000)\sum_sw_s$, and the ratio within
$3\eps/1000+\eps/(1000m)\le\eps/100$.
\step{1}{7} An instance with spread at most $\Spread$ satisfies $n'\pi_{ij}\le e^{\Spread}$.
\pf Every $w_j\ge e^{-\Spread}$, so $\mu\ge e^{-\Spread}$ and $n'\pi_{ij}=w_j/\mu\le e^{\Spread}$.
\qedstep{1}{8}
\pf By \sref{1}{4}, \sref{1}{5} and \sref{1}{6}, with probability at least $1-\delta$ every output is within
$2\eps/3+\eps/3=\eps$; \sref{1}{2} counts the operations and \sref{1}{7} gives the last sentence.
\end{steps}
\end{proof}

\subsection{Quadratic time above the threshold}\label{app:ldov-lb}

\thmldovlb*

\begin{proof}
\begin{steps}
\step{1}{1} \Let $c\ge1$ be the integer of \cref{hyp:ldov} for $\gamma/2$, \Let $\tau=\lceil4/\theta\rceil$, and
apply \cref{fact:chen} with parameters $c$, $\gamma/4$ and $\tau$; it gives $n_0$, a dimension
$d_{\mathrm C}\le\tau^{\poly(4c/\gamma)}\log n$ and an integer $T\ge c\log n$. \Let $C=2\tau^{\poly(4c/\gamma)}$,
so that $d_{\mathrm C}+1\le\lceil C\log n\rceil$, and \Let $\eta=(1-2\eps)/4$.
\pf $1\le\tau^{\poly(4c/\gamma)}\log n$ for $n\ge2$. Also $\eta\in(0,1/4]$.
\step{1}{2} \Assume an algorithm $\mathcal A$ solves $\ATT(n,\lceil C\log n\rceil,(1+\theta)\ln n,\eps)$ in
time $O(n^{2-\gamma})$ on the instances described in the theorem. \Prove $\OV_{n,\lceil c\log n\rceil}$ can
be solved in time $O(n^{2-\gamma/2})$, which contradicts the choice of $c$.
\step{1}{3} \Let $(A_\psi,B_\psi)$ be one of the instances of \cref{fact:chen}, \Let $\xi$ be a rational with
$\ln((1-\eta)/\eta)\le\xi\le\ln((1-\eta)/\eta)+1/10$, \Let $\lambda$ be a rational of $O(\log n)$ bits with
$\ln n+2\ln(1/\eta)+1/10\le\lambda T(1-1/\tau)\le\ln n+2\ln(1/\eta)+1/5$, computed from rational approximations of
$\ln n$ and $\ln(1/\eta)$, and \Let $t^*=\lambda T-\xi$. \Let the attention instance $I_\psi$ have the queries $q_x=(\lambda x,t^*)$ for
$x\in A_\psi$ and one zero query, the keys $k_y=(y,0)$ with value $1$ for $y\in B_\psi$, and the dummy key
$k^*=(0,1)$ with value $0$.
\pf $I_\psi$ has $n+1$ queries, $n+1$ keys, dimension $d_{\mathrm C}+1$, $d_v=1$, values in $\{0,1\}$ and
rational entries of $O(\log n)$ bits.
\step{1}{4} Every logit of $I_\psi$ lies in $[0,\lambda T]$, and $\lambda T\le(1+\theta)\ln(n+1)$ for all
$n\ge n_1(\theta,\eps)$.
\begin{steps}
\step{2}{1} $\ln n+2\ln(1/\eta)+1/10\le\lambda T(1-1/\tau)$ and $\lambda T\le(\ln n+2\ln(1/\eta)+1/5)/(1-1/\tau)$.
\pf By the choice of $\lambda$.
\step{2}{2} The logits of $q_x$ are $\lambda\ip xy\in[0,\lambda T]$ and $t^*\in[0,\lambda T]$; the zero query has
all logits $0$.
\pf \cref{fact:chen}(i) gives $\ip xy\in[0,T]$. By \sref{2}{1},
$\lambda T\ge\ln(1/\eta)+1/10\ge\xi$, since $\xi\le\ln((1-\eta)/\eta)+1/10$; so $t^*\ge0$.
\step{2}{3} $\lambda T\le(1+\theta/2)(\ln n+2\ln(1/\eta)+1/5)$.
\pf By \sref{2}{1} and $1/(1-1/\tau)\le1+2/\tau\le1+\theta/2$, because $1/\tau\le\theta/4\le1/4$.
\qedstep{2}{4}
\pf By \sref{2}{2} and \sref{2}{3}, since $(1+\theta/2)(2\ln(1/\eta)+1/5)\le(\theta/2)\ln n$ for
$n\ge n_1(\theta,\eps)$.
\end{steps}
\step{1}{5} \Let $o_x$ be the output of $q_x$ in $I_\psi$. If some $y\in B_\psi$ has $\ip xy=T$, then
$o_x\ge1-\eta$. If every $y\in B_\psi$ has $\ip xy\le T/\tau$, then $o_x\le\eta$.
\begin{steps}
\step{2}{1} $o_x=S_x/(S_x+e^{t^*})$ with $S_x=\sum_{y\in B_\psi}e^{\lambda\ip xy}$.
\pf The real keys have value $1$ and the dummy key has value $0$.
\step{2}{2} If $\ip xy=T$ for some $y$, then $o_x\ge1-\eta$.
\pf $S_x\ge e^{\lambda T}=e^{\xi}e^{t^*}$, so $o_x\ge e^{\xi}/(e^{\xi}+1)\ge1-\eta$, as $e^{\xi}\ge(1-\eta)/\eta$.
\step{2}{3} If $\ip xy\le T/\tau$ for all $y$, then $o_x\le\eta$.
\pf $o_x\le S_x/e^{t^*}\le n\exp(\lambda T/\tau-\lambda T+\xi)=ne^{\xi}e^{-\lambda T(1-1/\tau)}$. By \sref{1}{4},
this is at most $e^{\xi-1/10}\eta^2\le((1-\eta)/\eta)\eta^2\le\eta$.
\qedstep{2}{4}
\pf By \sref{2}{1}, \sref{2}{2} and \sref{2}{3}.
\end{steps}
\step{1}{6} \Let $N_\psi\le2n^{\gamma/4}$ be the number of instances. \Let the algorithm for $\OV$ solve inputs with
$n<\max\{n_0,n_1,\tau\}$ by brute force; otherwise it computes the instances of \cref{fact:chen}, builds each
$I_\psi$, runs $\mathcal A$ on it $R=\lceil18\ln(3N_\psi)\rceil$ times, and declares $\psi$ positive if in a
majority of the runs some query $q_x$ receives an output above $1/2$. It answers YES if and only if some
$\psi$ is positive. It errs with probability at most $1/3$.
\begin{steps}
\step{2}{1} A run of $\mathcal A$ that succeeds reports an output above $1/2$ for every query with
$o_x\ge1-\eta$, and for no query with $o_x\le\eta$. The zero query is ignored.
\pf A successful run is within $\eps$ of every output, and $1-\eta-\eps>1/2>\eta+\eps$, because
$\eta+\eps=(1+2\eps)/4<1/2$.
\step{2}{2} If $(A,B)$ has an orthogonal pair, some instance $\psi^*$ has a query with $o_x\ge1-\eta$. Otherwise
every query of every $I_\psi$ has $o_x\le\eta$.
\pf \cref{fact:chen}(ii) and (iii) with \sref{1}{5}.
\step{2}{3} If $(A,B)$ has an orthogonal pair, $\psi^*$ is declared positive with probability at least $1-1/(3N_\psi)$.
If not, each $\psi$ is declared positive with probability at most $1/(3N_\psi)$.
\pf Each run succeeds independently with probability at least $2/3$. By Hoeffding's inequality, at least
half of the $R$ runs fail with probability at most $e^{-R/18}\le1/(3N_\psi)$. If a majority succeeds, the
declaration about $\psi^*$, respectively about $\psi$, is the one given by \sref{2}{1} and \sref{2}{2}.
\qedstep{2}{4}
\pf On YES inputs, by \sref{2}{3} for $\psi^*$. On NO inputs, by \sref{2}{3} and a union bound over the
$N_\psi$ instances.
\end{steps}
\step{1}{7} The algorithm of \sref{1}{6} runs in time $O(n^{2-\gamma/2})$.
\pf \cref{fact:chen} takes time $n^{1+\gamma/4}\poly(\log n)$, building the instances takes
$N_\psi O(nd_{\mathrm C})$, and the calls take $N_\psi R\cdot O((n+1)^{2-\gamma})=O(n^{2-3\gamma/4}\log n)$.
By \sref{1}{1} and \sref{1}{4}, each $I_\psi$ is an instance of
$\ATT(n+1,\lceil C\log(n+1)\rceil,(1+\theta)\ln(n+1),\eps)$ of the stated form, so the assumption on $\mathcal A$
applies.
\qedstep{1}{8}
\pf \sref{1}{6} and \sref{1}{7} contradict \cref{hyp:ldov} for $\gamma/2$, so the algorithm $\mathcal A$ of
\sref{1}{2} does not exist.
\end{steps}
\end{proof}

\begin{remark}\label[remark]{rem:entries}
The instances $I_\psi$ in the proof of \cref{thm:ldovlb} can be written in the normalization $\exp(QK^\top/d')$ of~\cite{AS23} with all
entries in $[-B,B]$ for $B^2=O_{\gamma,\theta,\eps}(\ln n)$ and $d'=O_{\gamma,\theta}(\log n)$.
\end{remark}

\begin{proof}
\begin{steps}
\step{1}{1} Replace the last coordinate by a block of $T+1$ coordinates. The query $q_x$ gets
$\lambda u$ there, where $u\in[0,1]^{T+1}$ has coordinate sum $t^*/\lambda\le T$; the dummy key gets the
all-ones vector; the real keys get zeros. All logits are unchanged.
\pf $\ip{\lambda u}{\ind}=t^*$, and the real keys contribute nothing in the new block.
\step{1}{2} Now every query entry lies in $[0,\lambda]$ and every key entry in $\{0,1\}$. \Let
$d'=d_{\mathrm C}+T+1$, \Let $s$ be a rational with $\sqrt{d'/\lambda}\le s\le2\sqrt{d'/\lambda}$, and \Let
$Q'=sQ$ and $K'=(d'/s)K$. Then $Q'K'^\top/d'=QK^\top$, and all entries of $Q'$ and $K'$ lie in $[-B,B]$ for
$B^2=4d'\lambda$.
\pf The entries of $Q'$ are at most $s\lambda\le2\sqrt{d'\lambda}$, and those of $K'$ at most
$d'/s\le\sqrt{d'\lambda}$.
\qedstep{1}{3}
\pf $d'\lambda\le(d_{\mathrm C}+T+1)(\ln n+2\ln(1/\eta)+1/5)/(T(1-1/\tau))$ by step \sref{2}{1} of \sref{1}{4} in the proof of \cref{thm:ldovlb}, and
$(d_{\mathrm C}+T+1)/T\le\tau^{\poly(4c/\gamma)}/c+2$ depends only on $\gamma$ and $\theta$, because $T\ge c\log n$. Finally
$d'\le2d_{\mathrm C}+1=O_{\gamma,\theta}(\log n)$, because $T\le d_{\mathrm C}$.
\end{steps}
\end{proof}

\corladditive*

\begin{proof}
\begin{steps}
\step{1}{1} Repeat the proof of \cref{thm:ldovlb} with $\tau=\lceil\log n\rceil$ in \sref{1}{1}, for
$n\ge16$. Then $d_{\mathrm C}\le\tau^{\poly(4c/\gamma)}\log n\le(\log n)^{C-1}$ for a constant $C$ and large $n$.
\pf \Cref{fact:chen} holds for every real $\tau\ge4$ once $n\ge n_0$, where $n_0$ does not depend on $\tau$, and
its dimension bound is explicit in $\tau$.
\step{1}{2} All logits lie in $[0,\lambda T]$ with $\lambda T\le\ln n+2\ln(1/\eta)+2$ for large $n$.
\pf By step \sref{2}{1} of \sref{1}{4} in that proof, $\lambda T\le(\ln n+2\ln(1/\eta)+1/5)(1+2/\log n)$, which is
$\ln n+2\ln(1/\eta)+1/5+2\ln2+o(1)$. Finally $2\ln(1/\eta)=2\ln(4/(1-2\eps))$, and for $\eps=1/6$ the bound is
$\ln n+2\ln6+2<\ln n+6$.
\qedstep{1}{3}
\pf Steps \sref{1}{5} and \sref{1}{6} of that proof use only items (i)--(iii) of \cref{fact:chen} and the bound
$\lambda T(1-1/\tau)\ge\ln n+2\ln(1/\eta)+1/10$, so they hold unchanged; the condition $1/\tau\le\theta/4$ was used
only for the spread bound, which \sref{1}{2} replaces. In step \sref{1}{7}, \cref{fact:chen} now takes time
$n^{1+\gamma/4}\poly(\log n)$ because $d_{\mathrm C}$ is polylogarithmic, building the instances takes
$N_\psi O(nd_{\mathrm C})=O(n^{1+\gamma/4}\poly(\log n))$, and the calls take $O(n^{2-3\gamma/4}\log n)$ as before; by
\sref{1}{1} and \sref{1}{2}, each $I_\psi$ is an instance of
$\ATT(n+1,\lceil(\log(n+1))^C\rceil,\ln(n+1)+2\ln(1/\eta)+2,\eps)$ of the stated form. Step \sref{1}{8} applies verbatim.
\end{steps}
\end{proof}

\subsection{The exponent below the threshold}\label{app:curve}

\thmcurve*

\begin{proof}
We may assume that $\alpha$ is rational. For real $\alpha$, choose a rational $\tilde\alpha\in(\alpha-\gamma,\alpha]$ and let
$\tilde\gamma=\gamma-\alpha+\tilde\alpha$, so that $0<\tilde\gamma<\tilde\alpha$; the rational case gives $C$ such that spread
$(1+\theta)\tilde\alpha\ln n\le(1+\theta)\alpha\ln n$ has no $O(n^{1+\tilde\alpha-\tilde\gamma})=O(n^{1+\alpha-\gamma})$ algorithm in
dimension $\lceil C\log n\rceil$, which is the claim for $\alpha$.
\begin{steps}
\step{1}{1} \Let $c$, $\tau=\lceil4/\theta\rceil$, $n_0$, $d_{\mathrm C}$, $T$, $C$ and $\eta$ be as in step \sref{1}{1} of the
proof of \cref{thm:ldovlb}, so that $c$ is the integer of \cref{hyp:ldov} for $\gamma/2$, \cref{fact:chen} is applied
with parameters $c$, $\gamma/4$ and $\tau$, and $d_{\mathrm C}+1\le\lceil C\log n\rceil$. \Let $x(\psi,\cdot)$ and $y$ be the maps
of \cref{fact:chen}(iv).
\pf As there.
\step{1}{2} \Assume an algorithm $\mathcal A$ solves $\ATT(N,\lceil C\log N\rceil,(1+\theta)\alpha\ln N,\eps)$ in time
$O(N^{1+\alpha-\gamma})$ on the instances described in the theorem. \Prove $\OV_{n,\lceil c\log n\rceil}$ can be solved
in time $O(n^{2-\gamma/2})$, which contradicts the choice of $c$.
\step{1}{3} \Let $(A,B)$ be an instance of $\OV_{n,\lceil c\log n\rceil}$ and $n_B=\lceil n^{\alpha}\rceil$. Partition $B$ into
$J$ groups $B_1,\dots,B_J$ of at most $n_B$ vectors each, and for each $j$ \Let $M_j=\lceil n/(|B_j|+1)\rceil$ and
$N_j=M_j(|B_j|+1)$. Then $J\le2n^{1-\alpha}$ and $n\le N_j\le2n$.
\pf $J=\lceil n/n_B\rceil\le n^{1-\alpha}+1$. $N_j\ge n$ by the choice of $M_j$, and $N_j<n+|B_j|+1$, so the integer
$N_j$ is at most $n+|B_j|\le2n$.
\step{1}{4} \Let $\xi$ be a rational with $\ln((1-\eta)/\eta)\le\xi\le\ln((1-\eta)/\eta)+1/10$, \Let $\lambda$ be a rational of
$O(\log n)$ bits with $\alpha\ln n+2\ln(1/\eta)+1\le\lambda T(1-1/\tau)\le\alpha\ln n+2\ln(1/\eta)+11/10$, computed from
rational approximations of $\ln n$ and $\ln(1/\eta)$, and \Let $t^*=\lambda T-\xi$. For each $j$ and $\psi$ \Let the instance
$I_{j,\psi}$ have the queries $q_a=(\lambda x(\psi,a),t^*)$ for $a\in A$ and $N_j-n$ zero queries; $M_j$ keys equal to
$(y(b),0)$ with value $1$ for each $b\in B_j$; and $M_j$ keys equal to $(0,1)$ with value $0$.
\pf $I_{j,\psi}$ has $N_j$ queries, $N_j$ keys, dimension $d_{\mathrm C}+1$, $d_v=1$, values in $\{0,1\}$ and rational
entries of $O(\log n)$ bits, and it is built in time $O(N_jd_{\mathrm C})$ from the vectors $x(\psi,a)$ and $y(b)$.
\step{1}{5} Every logit of $I_{j,\psi}$ lies in $[0,\lambda T]$, and $\lambda T\le(1+\theta)\alpha\ln n\le(1+\theta)\alpha\ln N_j$
for all $n\ge n_1(\alpha,\theta,\eps)$.
\begin{steps}
\step{2}{1} $\alpha\ln n+2\ln(1/\eta)+1\le\lambda T(1-1/\tau)\le\alpha\ln n+2\ln(1/\eta)+11/10$.
\pf By the choice of $\lambda$.
\step{2}{2} The logits of $q_a$ are $\lambda\ip{x(\psi,a)}{y(b)}\in[0,\lambda T]$ and $t^*\in[0,\lambda T]$; zero queries
have all logits $0$.
\pf \Cref{fact:chen}(i) and (iv) give $\ip{x(\psi,a)}{y(b)}\in[0,T]$. By \sref{2}{1}, $\lambda T\ge\ln(1/\eta)+1\ge\xi$,
since $\xi\le\ln((1-\eta)/\eta)+1/10$; so $t^*\ge0$.
\step{2}{3} $\lambda T\le(1+\theta/2)(\alpha\ln n+2\ln(1/\eta)+11/10)$.
\pf By \sref{2}{1} and $1/(1-1/\tau)\le1+2/\tau\le1+\theta/2$, because $1/\tau\le\theta/4\le1/4$.
\qedstep{2}{4}
\pf By \sref{2}{2} and \sref{2}{3}, since $(1+\theta/2)(2\ln(1/\eta)+11/10)\le(\theta/2)\alpha\ln n$ for
$n\ge n_1(\alpha,\theta,\eps)$, and $N_j\ge n$.
\end{steps}
\step{1}{6} \Let $o_a$ be the output of $q_a$ in $I_{j,\psi}$. If some $b\in B_j$ has $\ip{x(\psi,a)}{y(b)}=T$, then
$o_a\ge1-\eta$. If every $b\in B_j$ has $\ip{x(\psi,a)}{y(b)}\le T/\tau$, then $o_a\le\eta$.
\begin{steps}
\step{2}{1} $o_a=S_a/(S_a+e^{t^*})$ with $S_a=\sum_{b\in B_j}e^{\lambda\ip{x(\psi,a)}{y(b)}}$.
\pf Every key occurs $M_j$ times, so every term of the numerator and of the denominator of the softmax is
multiplied by $M_j$. The real keys have value $1$ and the dummy keys value $0$.
\step{2}{2} If $\ip{x(\psi,a)}{y(b)}=T$ for some $b\in B_j$, then $o_a\ge1-\eta$.
\pf $S_a\ge e^{\lambda T}=e^{\xi}e^{t^*}$, so $o_a\ge e^{\xi}/(e^{\xi}+1)\ge1-\eta$, as $e^{\xi}\ge(1-\eta)/\eta$.
\step{2}{3} If $\ip{x(\psi,a)}{y(b)}\le T/\tau$ for all $b\in B_j$, then $o_a\le\eta$.
\pf $o_a\le S_a/e^{t^*}\le n_B\exp(\lambda T/\tau-\lambda T+\xi)=n_Be^{\xi}e^{-\lambda T(1-1/\tau)}$. By \sref{2}{1} of
\sref{1}{5} and $n_B\le2n^{\alpha}$, this is at most $2e^{\xi-1}\eta^2\le2e^{-9/10}((1-\eta)/\eta)\eta^2\le\eta$, since
$2e^{-9/10}<1$.
\qedstep{2}{4}
\pf By \sref{2}{1}, \sref{2}{2} and \sref{2}{3}.
\end{steps}
\step{1}{7} \Let $N_\psi\le2n^{\gamma/4}$ be the number of indices $\psi$. \Let the algorithm for $\OV$ solve inputs with
$n<\max\{n_0,n_1,\tau\}$ by brute force; otherwise it computes $x(\psi,a)$ and $y(b)$ for all $\psi$, $a\in A$ and $b\in B$,
builds every $I_{j,\psi}$, runs $\mathcal A$ on it $R=\lceil18\ln(3JN_\psi)\rceil$ times, and declares $(j,\psi)$ positive
if in a majority of the runs some query $q_a$ receives an output above $1/2$. It answers YES if and only if some
$(j,\psi)$ is positive. It errs with probability at most $1/3$.
\begin{steps}
\step{2}{1} A run of $\mathcal A$ that succeeds reports an output above $1/2$ for every query with $o_a\ge1-\eta$,
and for no query with $o_a\le\eta$. The zero queries are ignored.
\pf $1-\eta-\eps>1/2>\eta+\eps$, because $\eta+\eps=(1+2\eps)/4<1/2$.
\step{2}{2} If $\ip{a^*}{b^*}=0$ with $a^*\in A$ and $b^*\in B_{j^*}$, then some $I_{j^*,\psi^*}$ has $o_{a^*}\ge1-\eta$. If
$(A,B)$ has no orthogonal pair, every query of every $I_{j,\psi}$ has $o_a\le\eta$.
\pf \Cref{fact:chen}(iv) and \sref{1}{6}.
\step{2}{3} In the first case $(j^*,\psi^*)$ is declared positive with probability at least $1-1/(3JN_\psi)$. In the
second, each $(j,\psi)$ is declared positive with probability at most $1/(3JN_\psi)$.
\pf Each run succeeds independently with probability at least $2/3$. By Hoeffding's inequality, at least half of
the $R$ runs fail with probability at most $e^{-R/18}\le1/(3JN_\psi)$. If a majority succeeds, the declaration is
the one given by \sref{2}{1} and \sref{2}{2}.
\qedstep{2}{4}
\pf On YES inputs, by \sref{2}{3} for $(j^*,\psi^*)$. On NO inputs, by \sref{2}{3} and a union bound over the
$JN_\psi$ instances.
\end{steps}
\step{1}{8} The algorithm of \sref{1}{7} runs in time $O(n^{2-\gamma/2})$.
\pf \Cref{fact:chen} takes time $n^{1+\gamma/4}\poly(\log n)$. Building the instances takes
$JN_\psi\cdot O(nd_{\mathrm C})=O(n^{2-\alpha+\gamma/4}\log n)$, and the calls take
$JN_\psi R\cdot O((2n)^{1+\alpha-\gamma})=O(n^{2-3\gamma/4}\log n)$. Both are $O(n^{2-\gamma/2})$, the first because
$\gamma<\alpha$. By \sref{1}{1} and \sref{1}{5}, after padding with zero coordinates each $I_{j,\psi}$ is an instance of
$\ATT(N_j,\lceil C\log N_j\rceil,(1+\theta)\alpha\ln N_j,\eps)$ of the stated form, so the assumption on $\mathcal A$
applies.
\qedstep{1}{9}
\pf \sref{1}{7} and \sref{1}{8} contradict \cref{hyp:ldov} for $\gamma/2$, so the algorithm $\mathcal A$ of \sref{1}{2}
does not exist.
\end{steps}
\end{proof}

\section{Proofs for Section~\ref{sec:precision}}\label{app:precision}

\subsection{Counting modulo \texorpdfstring{$r+1$}{r+1}}\label{app:parity}

\thmparity*

\begin{proof}
\begin{steps}
\step{1}{1} \Let $c\ge1$ be the integer of \cref{hyp:ldov} for $\gamma/2$, and \Assume an algorithm $\mathcal A$
solves the problem in the statement in time $O(N^{2-\gamma})$ on instances of size $N$ of the stated form.
\Prove $\OV_{n,m}$ with $m=\lceil c\log n\rceil$ can be solved in time $O(n^{2-\gamma/2})$, which contradicts the
choice of $c$.
\step{1}{2} \Let $(A,B)$ be an instance of $\OV_{n,m}$. If $0^m\in A$, the answer is YES. Otherwise every
$a\in A$ has $\ip a{\ind}\ge1$, where $\ind$ is the all-ones vector.
\pf The zero vector is orthogonal to every vector of $B$.
\step{1}{3} \Let $N=2n$, and \Let $n_2$ be such that $r(N')\le N'$ and $w(N')\le\frac12\log N'$ for all $N'\ge n_2$;
inputs with $2n<n_2$ are solved by brute force in time $O(1)$, so assume $N\ge n_2$. \Let $r=r(N)$, $w=w(N)$,
$K_0=\lceil m/w\rceil$, and partition $[m]$ into consecutive blocks $B_1,\dots,B_{K_0}$ of size at most $w$. For
$a,b'\in\{0,1\}^m$ \Let $F(a,b')$ be the number of blocks $t$ with
$a_kb'_k=1$ for some $k\in B_t$. Then $F(a,b')=\ip{\phi(a)}{\psi(b')}$, where $\phi(a)$ and $\psi(b')$ are indexed
by the pairs $(t,S)$ with $\emptyset\ne S\subseteq B_t$ and
\[
\phi(a)_{t,S}=(-1)^{|S|+1}\prod_{k\in S}a_k,\qquad \psi(b')_{t,S}=\prod_{k\in S}b'_k .
\]
They have $d_0=\sum_t(2^{|B_t|}-1)\le K_0(2^w-1)$ coordinates, with entries in $\{-1,0,1\}$ and $\{0,1\}$.
\pf For each block, $1-\prod_{k\in B_t}(1-a_kb'_k)$ is $1$ if $a$ and $b'$ share a one in $B_t$ and $0$ otherwise,
and expanding the product gives $\sum_{\emptyset\ne S\subseteq B_t}(-1)^{|S|+1}\prod_{k\in S}a_kb'_k$. Sum over $t$.
\step{1}{4} \Let $z=1+1/r$, $\lambda=\ln z$, $\eps_0=r^{K_0}/(32n(r+1)^{2K_0})$, and \Let $\lambda'$ be a rational with
$\lambda-\eps_0/(12K_0)\le\lambda'\le\lambda$. For a sublist $B'$ of $B$ \Let the instance $I(B')$ have the queries
$q_a=\lambda'\phi(a)$ for $a\in A$ and $n$ zero queries; for each $b'\in B$ a key equal to $\psi(b')$ if $b'\in B'$
and to $\psi(\ind)$ otherwise, with value $0$; and $n$ keys equal to $0$ with value $1$. Then $\lambda'>0$.
\pf $\lambda'$ exists with $O(\log(K_0/\eps_0))=O(K_0\log(r+1)+\log n)=O(\log^2n)$ bits, because $K_0\le m$ and
$r\le N$; this is $O(\log(N/\eps))$, as the model allows. It is positive because $\lambda=\ln(1+1/r)\ge1/(r+1)$, while
$\eps_0/(12K_0)\le1/(384n(r+1))$ since $r^{K_0}\le(r+1)^{K_0}$. $I(B')$ has $N$ queries, $N$ keys, dimension $d_0$,
$d_v=1$ and values in $\{0,1\}$. Since $w\le\frac12\log N$, $2^w\le\sqrt{2n}$ and $d_0\le m\sqrt{2n}$, so $I(B')$ is
computed in time $O(n^{3/2}\poly(\log n))$.
\step{1}{5} $I(B')$ is an instance of the problem in the statement for size $N$.
\pf $K_0\le\lceil\lceil c\log N\rceil/w\rceil=K$, so $d_0\le K(2^w-1)$ and padding with zero coordinates reaches
dimension $d$. A query $q_a$ has logits $\lambda'F(a,\cdot)\in[0,\lambda'K_0]\subseteq[0,\Spread]$ for the keys
$\psi(\cdot)$ and $0$ for the zero keys; zero queries have all logits $0$. The precision is handled in
\sref{1}{7}.
\step{1}{6} \Let $o_a$ be the output of $q_a$ when $\lambda'$ is replaced by $\lambda$, \Let
$S_a=\sum_{b'\in B}z^{F(a,\tilde b')}$, where $\tilde b'$ is $b'$ if $b'\in B'$ and $\ind$ otherwise, and \Let
$N_a=|\{b'\in B':\ip a{b'}=0\}|$. Then $o_a=n/(n+S_a)$, the number $X_a=r^{K_0}S_a$ is an integer, and
$X_a\equiv r^{K_0}N_a\pmod{r+1}$.
\begin{steps}
\step{2}{1} $o_a=n/(n+S_a)$.
\pf The $n$ zero keys have logit $0$ and value $1$; the other keys have value $0$ and weight
$e^{\lambda F(a,\tilde b')}=z^{F(a,\tilde b')}$.
\step{2}{2} For $0\le s\le K_0$, $r^{K_0}z^s=(r+1)^sr^{K_0-s}$ is an integer, divisible by $r+1$ if $s\ge1$, and equal
to $r^{K_0}$ if $s=0$.
\pf $z^s=(r+1)^s/r^s$, and $F$ takes values in $\{0,\dots,K_0\}$.
\step{2}{3} $F(a,\tilde b')=0$ holds exactly for the $N_a$ kept vectors $b'\in B'$ with $\ip a{b'}=0$.
\pf $F(a,b')=0$ if and only if $a$ and $b'$ share no one, that is, $\ip a{b'}=0$. For a dropped $b'$,
$F(a,\ind)\ge1$ by \sref{1}{2}.
\qedstep{2}{4}
\pf Sum \sref{2}{2} over the keys and use \sref{2}{3}.
\end{steps}
\step{1}{7} \Assume $\|\tilde o-o'\|_\infty\le\eps$ for the true outputs $o'$ of $I(B')$, with $\eps$ as in the
statement at size $N$, and \Let $\hat o_a$ be the multiple of $\eps_0/8$ nearest to $\min\{1,\max\{\eps_0,\tilde o_a\}\}$.
Then $X_a=\lfloor r^{K_0}n(1/\hat o_a-1)+1/2\rfloor$ for every $a\in A$.
\begin{steps}
\step{2}{1} $\eps\le\eps_0/2$.
\pf $\eps=1/(64N(r+1)^{2K})$ and $\eps_0/2\ge1/(64n(r+1)^{2K_0})$, since $r^{K_0}\ge1$, $n\le N$ and $K_0\le K$.
\step{2}{2} $|o'_a-o_a|\le\eps_0/4$.
\pf The logits of $q_a$ change by at most $\eta=K_0(\lambda-\lambda')\le\eps_0/12$, and \cref{lem:perturb} gives
$e^{2\eta}-1\le3\eta$ because $\eta\le1/4$.
\step{2}{3} \Let $E=z^{K_0}$. Then $o_a\ge1/(2E)\ge2\eps_0$ and $|\hat o_a-o_a|\le\eps_0$.
\pf $S_a\le nE$ gives $o_a\ge1/(1+E)\ge1/(2E)$, and $1/(2E)=r^{K_0}/(2(r+1)^{K_0})\ge2\eps_0$. By \sref{2}{1} and
\sref{2}{2}, $|\tilde o_a-o_a|\le3\eps_0/4$. Since $o_a\in[\eps_0,1]$, replacing $\tilde o_a$ by
$\min\{1,\max\{\eps_0,\tilde o_a\}\}$ does not increase its distance to $o_a$, and rounding to a multiple of $\eps_0/8$
adds at most $\eps_0/16$.
\step{2}{4} $|n(1/\hat o_a-1)-S_a|\le1/(4r^{K_0})$.
\pf By \sref{2}{3}, $\hat o_a\ge o_a-\eps_0\ge o_a/2$, and $S_a=n/o_a-n$ by \sref{1}{6}. So
$|n/\hat o_a-n/o_a|=n|o_a-\hat o_a|/(o_a\hat o_a)\le2n\eps_0/o_a^2\le8n\eps_0E^2=8n\eps_0(r+1)^{2K_0}/r^{2K_0}=1/(4r^{K_0})$.
\qedstep{2}{5}
\pf Multiply \sref{2}{4} by $r^{K_0}$: the real number $r^{K_0}n(1/\hat o_a-1)$ is within $1/4$ of the integer $X_a$.
\end{steps}
\step{1}{8} \Let the algorithm run $L=4$ rounds. In each round it draws $B'$ by keeping every $b'\in B$
independently with probability $1/2$, runs $\mathcal A$ on $I(B')$ independently $R=\lceil18\ln40\rceil$ times,
takes the coordinatewise median $\tilde o$, computes $\hat o_a$ and $X_a$ as in \sref{1}{7} and
$\rho_a=X_a\cdot(r^{K_0})^{-1}\bmod(r+1)$ for every $a$. It answers YES if some $\rho_a\ne0$ in some round, and NO otherwise. It errs with probability at
most $1/3$.
\begin{steps}
\step{2}{1} In each round, with probability at least $39/40$, the median satisfies the hypothesis of
\sref{1}{7}, and then $\rho_a=N_a\bmod(r+1)$ for all $a$.
\pf Each run satisfies $\|\cdot-o'\|_\infty\le\eps$ with probability at least $2/3$. By Hoeffding's inequality, at
least half of the runs fail with probability at most $e^{-R/18}\le1/40$. Otherwise, in every coordinate more than
half of the values lie within $\eps$ of $o'$, and so does their median. Then \sref{1}{7} and \sref{1}{6} give
$X_a\equiv r^{K_0}N_a$, and $r^{K_0}$ is invertible modulo $r+1$ since $\gcd(r,r+1)=1$.
\step{2}{2} If $(A,B)$ has no orthogonal pair, the algorithm answers NO with probability at least $9/10$.
\pf All $N_a=0$; by \sref{2}{1}, with probability at least $1-4/40$ every $\rho_a$ in every round is $0$.
\step{2}{3} If $\ip{a^*}{b^*}=0$ for some $a^*\in A$ and $b^*\in B$, then in each round
$N_{a^*}\not\equiv0\pmod{r+1}$ with probability at least $1/2$, independently of the other rounds.
\pf Condition on the choices for all $b'\ne b^*$. The two possible values of $N_{a^*}$ differ by $1$, and at most
one of them is divisible by $r+1\ge2$.
\qedstep{2}{4}
\pf By \sref{2}{2}, the error on NO instances is at most $1/10$. On YES instances, by \sref{2}{3} no round has
$N_{a^*}\not\equiv0$ with probability at most $1/16$, and by \sref{2}{1} some median is inaccurate with
probability at most $1/10$; otherwise $\rho_{a^*}\ne0$ in some round. The error is at most $1/16+1/10<1/3$.
\end{steps}
\step{1}{9} The algorithm runs in time $O(n^{2-\gamma/2})$.
\pf Computing $r(N)$ and $w(N)$ takes time $O(n)$. Building the $L$ instances takes time
$O(n^{3/2}\poly(\log n))$ by \sref{1}{4}. The algorithm makes $LR=O(1)$ calls of $\mathcal A$ on instances of size
$N=2n$, each in time $O(n^{2-\gamma})$. Reading their outputs, taking the medians by comparisons, and truncating each
median to $O(\log(1/\eps_0))$ bits before rounding cost $O(R)$ times the length of the outputs, which is at most the
running time of the calls. Computing $\lambda'$ to $O(\log^2n)$ bits takes $\poly(\log n)$ time. Each $\hat o_a$ is a multiple
of $\eps_0/8$ in $[\eps_0,1+\eps_0]$, so the $X_a$ and $\rho_a$ take $n\poly(\log n)$ operations on numbers of
$O(K_0\log(r+1)+\log n)=O(\log^2n)$ bits. The total is $O(n^{2-\gamma}+n^{3/2}\poly(\log n))=O(n^{2-\gamma/2})$, because
$\gamma<1$.
\qedstep{1}{10}
\pf \sref{1}{8} and \sref{1}{9} contradict the choice of $c$ in \sref{1}{1}.
\end{steps}
\end{proof}

\subsection{The polynomial method}\label{app:polymethod}

\thmpoly*

\begin{proof}
\begin{steps}
\step{1}{1} \Let $A_0=C/\ln2+3$, choose $\gamma_0\in(0,1]$ with $\gamma_0\ln(eA_0/\gamma_0)\le\eta/2$, and \Let
$\kappa=\min\{1/4,(\gamma_0/(2e))\exp(-(\beta+4)/\gamma_0)\}$, $R=2\kappa\ln n$ and $g=\lceil\gamma_0\ln n\rceil$.
\pf $\gamma\ln(eA_0/\gamma)\to0$ as $\gamma\to0$, so $\gamma_0$ exists.
\step{1}{2} Appending the coordinate $-\ip{q_i}{k_1}$ to each $q_i$ and the coordinate $1$ to each key gives an
instance with the same outputs, dimension at most $C\log n+1$, and all logits in $[-\kappa\ln n,\kappa\ln n]$.
\pf The logits of row $i$ become $\ell_{ij}-\ell_{i1}$, a shift that does not change $\pi_{ij}$, and they lie in
$[-\kappa\ln n,\kappa\ln n]$ because the spread is at most $\kappa\ln n$.
\step{1}{3} \Let every entry of the shifted queries, of the keys and of the values be rounded to the nearest
multiple of $2^{-L}$, with $L=\lceil K_1\log n\rceil$ for a constant $K_1$ depending on $\beta$ and on the bit length of the
input. For large $n$ this changes every logit by at most $n^{-\beta-3}$, moves every output by at most $4n^{-\beta-3}$, and
afterwards every entry is an integer multiple of $2^{-L}$ of absolute value at most $n^{K_1}$.
\pf The input entries are rationals of $O(\log n)$ bits, hence at most $n^{K_2}$ in absolute value for a constant
$K_2$, and so are the shifted entries. A logit is a sum of at most $C\log n+1$ products, each of which changes
by at most $2n^{K_2}2^{-L}+2^{-2L}$; with $K_1\ge K_2+\beta+5$ the total is at most $n^{-\beta-3}$. \Cref{lem:perturb}
bounds the effect of the logits by $e^{2n^{-\beta-3}}-1\le3n^{-\beta-3}$, and rounding the values moves each output by at
most $2^{-L}\le n^{-\beta-3}$.
\step{1}{4} \Let $P_g(x)=\sum_{t<g}x^t/t!$. For $|x|\le R$, $|P_g(x)/e^x-1|\le e^{2R}(eR/g)^g\le n^{-\beta-2}$ for large $n$.
\pf By Taylor's theorem with Lagrange remainder, $|e^x-P_g(x)|\le e^RR^g/g!$; divide by $e^x\ge e^{-R}$ and use
$g!\ge(g/e)^g$. Then $eR/g\le2e\kappa/\gamma_0\le\exp(-(\beta+4)/\gamma_0)$, so $(eR/g)^g\le n^{-\beta-4}$, and $e^{2R}=n^{4\kappa}\le n$.
All rounded logits lie in $[-R,R]$, because $\kappa\ln n+n^{-\beta-3}\le R$.
\step{1}{5} \Let $\Phi_q(x)=(x^\alpha/\alpha!)_{|\alpha|<g}$ and $\Phi_k(x)=(x^\alpha)_{|\alpha|<g}$, indexed by multi-indices
$\alpha$ with $|\alpha|<g$. Then $P_g(\ip qk)=\ip{\Phi_q(q)}{\Phi_k(k)}$, and both vectors have
$r_g=\binom{d'+g-1}{d'}\le\binom{d'+g}{g}$ coordinates, where $d'\le C\log n+1$ is the dimension after \sref{1}{2}.
\pf The multinomial theorem gives $\ip qk^t/t!=\sum_{|\alpha|=t}\prod_u(q_uk_u)^{\alpha_u}/\alpha_u!$.
\step{1}{6} $r_g\le(eA_0/\gamma_0)\,n^{\eta/2}$ for all large $n$.
\pf $\binom{d'+g}{g}\le(e(d'+g)/g)^g$, and $(d'+g)/g\le((C/\ln2)\ln n+1+\gamma_0\ln n+1)/(\gamma_0\ln n)\le A_0/\gamma_0$ for
large $n$. So $r_g\le(eA_0/\gamma_0)^{\gamma_0\ln n+1}=(eA_0/\gamma_0)\,n^{\gamma_0\ln(eA_0/\gamma_0)}$.
\step{1}{7} \Let the algorithm compute $\Phi_q(q_i)$ and $\Phi_k(k_j)$ for the rounded vectors, then
$U=\sum_j\Phi_k(k_j)v_j^\top$ and $u=\sum_j\Phi_k(k_j)$, and output $\tilde o_i=U^\top\Phi_q(q_i)/\ip{u}{\Phi_q(q_i)}$. It
uses $O(nr_g(d'+d_v))=O(n^{1+\eta})$ arithmetic operations on rationals of $O(\log^2n)$ bits.
\pf Each monomial of degree $t\ge1$ is a monomial of degree $t-1$ times one coordinate, so each vector takes
$O(r_g)$ operations after an $O(r_gd')$ enumeration of the multi-indices; the products and sums take
$O(nr_gd_v)$ operations, and by \sref{1}{6} the total is $O(n^{1+\eta})$. By \sref{1}{3}, a monomial of degree below
$g$ is an integer of $O(g\log n)$ bits divided by $2^{L(g-1)}$; with the common denominator $2^{L(g-1)}(g-1)!$ for
$\Phi_q$, and $2^L$ for the values, every number in the computation has a numerator of
$O(g\log n+\log(nr_g))=O(\log^2n)$ bits.
\qedstep{1}{8}
\pf By \sref{1}{5}, $\ip{u}{\Phi_q(q_i)}=\sum_jP_g(\ell'_{ij})$ and $U^\top\Phi_q(q_i)=\sum_jP_g(\ell'_{ij})v'_j$ for the rounded
logits $\ell'$ and values $v'$, so $\tilde o_i$ is the average of the $v'_j$ with weights $P_g(\ell'_{ij})$. By \sref{1}{4}
these weights are $e^{\ell'_{ij}}$ times factors in $[1-n^{-\beta-2},1+n^{-\beta-2}]$, which moves the average by at most
$3n^{-\beta-2}$, as in \cref{lem:perturb}. With \sref{1}{3}, the total error is at most $3n^{-\beta-2}+4n^{-\beta-3}\le n^{-\beta}$.
\end{steps}
\end{proof}

\subsection{Dimension matters at high precision}\label{app:dimension}

\proppolyhigh*

\begin{proof}
\begin{steps}
\step{1}{1} \Let $\gamma_1=2(\beta+5)/a$, $R=(\log n)^{1-a}+1$ and $g=\lceil\gamma_1\ln n/\ln\ln n\rceil$, and assume $n$ is
large.
\step{1}{2} Steps \sref{1}{2}, \sref{1}{3}, \sref{1}{5}, \sref{1}{7} and \sref{1}{8} of the proof of \cref{thm:poly} hold
with $d'\le(\log n)^C+1$, with $R$ and $g$ as in \sref{1}{1}, with the spread bound $(\log n)^{1-a}$ in place of
$\kappa\ln n$, and with steps \sref{1}{2} and \sref{1}{3} there carried out in the opposite order, provided that
$|P_g(x)/e^x-1|\le n^{-\beta-2}$ for $|x|\le R$ and $r_g\le n^{\eta/2}$.
\pf First every entry of the queries, keys and values is rounded to the nearest multiple of $2^{-L}$, as in step
\sref{1}{3} there; the input entries are rationals of $O(\log n)$ bits, hence at most $n^{K_2}$ in absolute value. A
logit is a sum of at most $(\log n)^C$ products, and $(\log n)^C(2n^{K_2-K_1}+n^{-2K_1})\le n^{-\beta-3}$
for large $n$ when $K_1\ge K_2+\beta+5$; so every logit moves by at most $n^{-\beta-3}$ and every output by at most
$4n^{-\beta-3}$. Then the coordinate $-\ip{\tilde q_i}{\tilde k_1}$ of the rounded vectors is appended to each query and $1$
to each key, as in step \sref{1}{2} there. This coordinate is a multiple of $2^{-2L}$ of absolute value $n^{O(1)}$, the
shift preserves the outputs of the rounded instance, and every shifted logit lies within
$(\log n)^{1-a}+2n^{-\beta-3}\le R$ of $0$. Step \sref{1}{5} holds in every dimension. Step \sref{1}{7} uses
$O(nr_g(d'+d_v))=O(n^{1+\eta/2}(\log n)^C)=O(n^{1+\eta})$ operations; with the grid $2^{-2L}$ in place of $2^{-L}$, a monomial
of degree below $g$ is an integer of $O(g\log n)$ bits divided by $2^{2L(g-1)}$, so every number has
$O(g\log n+\log(nr_g))=O(\log^2n)$ bits. Step \sref{1}{8} uses the Taylor bound of the proviso, the containment of the
shifted rounded logits in $[-R,R]$, and the rounding bound.
\step{1}{3} For $|x|\le R$, $|P_g(x)/e^x-1|\le e^{2R}(eR/g)^g\le n^{-\beta-2}$.
\pf The first inequality is shown in step \sref{1}{4} of the proof of \cref{thm:poly}. Since $a>0$,
$e^{2R}=e^{2(\log n)^{1-a}+2}\le n$ for large $n$. Since $a\le1$, $R\le2(\log n)^{1-a}$, and with $\ln n=\ln2\cdot\log n$,
\[
\frac{g}{eR}\ge\frac{\gamma_1\ln2}{2e}\cdot\frac{(\log n)^a}{\ln\ln n}.
\]
As $\ln\log n\ge\ln\ln n$, this gives $\ln(g/(eR))\ge a\ln\ln n-\ln\ln\ln n+\ln(\gamma_1\ln2/(2e))\ge(a/2)\ln\ln n$ for large
$n$, and so $g\ln(g/(eR))\ge(\gamma_1\ln n/\ln\ln n)(a/2)\ln\ln n=(\beta+5)\ln n$. Hence $(eR/g)^g\le n^{-\beta-5}$ and
$e^{2R}(eR/g)^g\le n^{-\beta-4}$.
\step{1}{4} $r_g\le n^{\eta/2}$.
\pf $r_g=\binom{d'+g-1}{g-1}\le(e(d'+g-1)/(g-1))^{g-1}$. For large $n$, $g-1\ge\gamma_1\ln n/(2\ln\ln n)$ and
$d'\le2(\log n)^C$, so
\[
\frac{d'+g-1}{g-1}=1+\frac{d'}{g-1}\le1+\frac{4(\log n)^C\ln\ln n}{\gamma_1\ln n}\le\Bigl(1+\frac6{\gamma_1}\Bigr)(\log n)^{C-1}\ln\ln n .
\]
With $g-1\le\gamma_1\ln n/\ln\ln n$ and $\ln\log n\le\ln\ln n+1$,
\[
\ln r_g\le\frac{\gamma_1\ln n}{\ln\ln n}\Bigl((C-1)(\ln\ln n+1)+\ln\ln\ln n+1+\ln\bigl(1+6/\gamma_1\bigr)\Bigr)
=\gamma_1(C-1)\ln n+o(\ln n).
\]
Since $\gamma_1(C-1)=2(\beta+5)(C-1)/a<\eta/2$ by the choice of $a$, $r_g\le n^{\eta/2}$ for large $n$.
\qedstep{1}{5}
\pf By \sref{1}{2}, \sref{1}{3} and \sref{1}{4}.
\end{steps}
\end{proof}

\section{Proofs for Section~\ref{sec:sat}}\label{app:sat}

\factwilliams*

\begin{proof}
\begin{steps}
\step{1}{1} \Let the variables be split into halves $X$ and $Y$. For $x\in\{0,1\}^X$ \Let $a_x\in\{0,1\}^M$
have $a_x[C]=1$ if and only if $x$ satisfies no literal of clause $C$ over $X$; define $b_y$ for
$y\in\{0,1\}^Y$ in the same way.
\step{1}{2} $(x,y)$ satisfies the formula if and only if $\ip{a_x}{b_y}=0$.
\pf $(x,y)$ falsifies $C$ if and only if $x$ satisfies no literal of $C$ over $X$ and $y$ none over $Y$, that is,
$a_x[C]=b_y[C]=1$.
\qedstep{1}{3}
\pf The lists $(a_x)_x$ and $(b_y)_y$ have $2^{N/2}$ entries each, repetitions included, and are computed
in time $2^{N/2}\poly(N,M)$.
\end{steps}
\end{proof}

\subsection{CNF-SETH in polylogarithmic dimension}\label{app:cnfseth}

\thmcnfseth*

\begin{proof}
\begin{steps}
\step{1}{1} \Let $c_0$ be the constant of \cref{hyp:cnfseth} for $\gamma/2$, and $C=c_0+1$. \Assume an algorithm
$\mathcal A$ solves $\ATT(n,\lceil(\log n)^C\rceil,\lceil(\log n)^C\rceil\ln(16n),1/6)$ in time $O(n^{2-\gamma})$.
\Prove CNF formulas with $N$ variables and at most $N^{c_0}$ clauses can be decided in time $O(2^{(1-\gamma/2)N})$.
\step{1}{2} \Let $F$ have $N$ variables, $N$ even after adding a dummy variable, and $M\le N^{c_0}$ clauses, and
\Let $(A,B)$ be the instance of $\OV_{n,M}$ of \cref{fact:williams}, $n=2^{N/2}$. Then $M\le(2\log n)^{c_0}$.
\step{1}{3} \Let $\lambda=\lceil10\ln(14n)\rceil/10$. \Let the instance $I$ have the queries $q_a=(-\lambda a,-11/10)$
for $a\in A$ and one zero query, the keys $k_b=(b,0)$ with value $1$ for $b\in B$, and the key $k^*=(0,1)$
with value $0$. Its size is $n+1$, its dimension $M+1\le\lceil(\log(n+1))^C\rceil$ for large $n$, and its
spread at most $(M+1)\ln(16n)$.
\pf The logits of $q_a$ are $-\lambda\ip ab\in[-\lambda M,0]$ and $-11/10$, and $\lambda M\le M(\ln(14n)+1/10)\le
M\ln(16n)$, as $\ln(16/14)>1/10$. The zero query has all logits $0$. Finally $(2\log n)^{c_0}+1\le(\log n)^{c_0+1}$
for large $n$.
\step{1}{4} If $a$ has an orthogonal partner in $B$, its output is at least $3/4$; otherwise at most $1/4$.
\pf The output is $S_a/(S_a+e^{-11/10})$ with $S_a=\sum_be^{-\lambda\ip ab}$. An orthogonal partner gives
$S_a\ge1$ and output at least $1/(1+e^{-11/10})>3/4$. Otherwise $S_a\le ne^{-\lambda}\le ne^{-\ln(14n)}$, and the
output is at most $S_ae^{11/10}\le e^{11/10}/14<1/4$.
\qedstep{1}{5}
\pf Run $\mathcal A$ once on $I$ and answer YES if and only if some $q_a$ receives an output above $1/2$. By
\sref{1}{4} and \cref{fact:williams} the answer is correct with probability at least $2/3$. The time is
$2^{N/2}\poly(N)+O((n+1)^{2-\gamma})=O(2^{(1-\gamma/2)N})$, contradicting the choice of $c_0$.
\end{steps}
\end{proof}

\subsection{Clause exponent below two}\label{app:below-two}

\lemmagap*

\begin{proof}
\begin{steps}
\step{1}{1} Pad Merlin's proof, the coins and Bob's message of the protocol of \cref{fact:rub} to exactly $p$,
$\rho$ and $\ell$ bits, and \Let $\nu(b,w)$ be Bob's message on input $b$ and coins $w$. \Let the $k$-fold protocol
use coins $w=(w_1,\dots,w_k)\in\{0,1\}^{k\rho}$, \Let Bob send $\nu_k(b,w)=(\nu(b,w_1),\dots,\nu(b,w_k))$, and \Let
Alice accept on proof $\mu$ if and only if she accepts every pair $(w_i,\nu(b,w_i))$ in the original protocol. Then disjoint inputs have a proof that is
accepted for all coins, and for intersecting inputs every proof is accepted with probability at most
$2^{-k}$.
\pf Unused coins do not change acceptance probabilities. For a fixed proof, the $k$ checks use independent
coins, so the acceptance probabilities multiply.
\step{1}{2} For $\mu\in\{0,1\}^p$ and $a\in A$ \Let $x_{\mu,a}\in\{0,1\}^{\{0,1\}^{k\rho}\times\{0,1\}^{k\ell}}$
have $x_{\mu,a}[w,\zeta]=1$ if and only if Alice accepts on input $a$, proof $\mu$, coins $w$ and message
$\zeta$. For $b\in B$ \Let $y_b[w,\zeta]=1$ if and only if $\zeta=\nu_k(b,w)$. Instance $\mu$ is
$((x_{\mu,a})_{a\in A},(y_b)_{b\in B})$.
\step{1}{3} $\ip{x_{\mu,a}}{y_b}$ equals the number of coin strings $w$ on which Alice accepts $a$, $b$ and $\mu$.
\pf For each $w$, the vector $y_b$ has exactly one $1$ in block $w$, at $\zeta=\nu_k(b,w)$.
\qedstep{1}{4}
\pf By \sref{1}{3}, every inner product is an integer in $[0,2^{k\rho}]$, which is (i). By \sref{1}{1}, an
orthogonal pair $(a,b)$ has a proof $\mu$ with inner product $2^{k\rho}$, which is (ii), and if there is no
orthogonal pair every inner product is at most $2^{-k}2^{k\rho}$, which is (iii). Each of the
$2^{k(\rho+\ell)}$ coordinates of each of the $(2^p+1)n$ vectors needs $k$ evaluations of the protocol's predicates,
each computable in time $\poly(m)$.
\end{steps}
\end{proof}

\thmbelowtwo*

\begin{proof}
\begin{steps}
\step{1}{1} \Let $D=\lceil(2\log n)^{c_0}\rceil$. Then $\OV_{n,D}$ cannot be solved in time $O(n^{2-\gamma/2})$.
\pf An algorithm in time $O(n^{2-\gamma/2})$ would decide CNF formulas with $N$ variables and at most $N^{c_0}$
clauses in time $O(2^{(1-\gamma/4)N})$ by \cref{fact:williams}, contradicting
$\mathrm{CNF\text{-}SETH}_{c_0}$ for $\gamma/4$.
\step{1}{2} \Let $k=\lceil\log(4/\theta)\rceil$ and $s=\lceil8a_1D\log D/(\gamma\log n)\rceil$. For large $n$,
$2\le s\le D$, Merlin's proof has $p\le(\gamma/8)\log n$ bits, and $k(\rho+\ell)\le K_0(\log n)^{c_0-1}(\log\log n)^2$
for a constant $K_0$ depending on $\gamma$, $\theta$ and $c_0$.
\pf $D\ge2\log n$, so $D\log D/\log n\to\infty$ and $\log D=O(\log\log n)$; hence $2\le s\le D$ for large $n$. By
\cref{fact:rub}, $p\le a_1(D/s)\log s\le(\gamma\log n/(8\log D))\log s\le(\gamma/8)\log n$. Also
$\rho\le a_2\log D$ and $\ell\le a_3s\log s=O(D\log^2D/(\gamma\log n))=O((\log n)^{c_0-1}(\log\log n)^2/\gamma)$.
\step{1}{3} \Let $K=K_0+1$. For each of the $2^p$ instances of \cref{lem:magap} with these parameters, build
the attention instance of step \sref{1}{3} in the proof of \cref{thm:ldovlb}, with $T_k$ in place of $T$ and
$2^k$ in place of $\tau$. It has $n+1$ queries and keys, dimension $2^{k(\rho+\ell)}+1\le d(n+1)$, all logits in
$[0,\lambda T_k]$ with $\lambda T_k\le(1+\theta)\ln n$ for large $n$, and a query $q_x$ has output at least $1-\eta$
if $x$ has a partner at inner product $T_k$ and at most $\eta$ if all its inner products are at most
$2^{-k}T_k$, where $\eta=(1-2\eps)/4$.
\pf Steps \sref{1}{4} and \sref{1}{5} of that proof use only that all inner products lie in $[0,T]$, that an instance
has at most $n$ real keys, and that $1/\tau\le\theta/4$; these hold with $T_k$ and $\tau=2^k\ge4/\theta$ by
\cref{lem:magap}(i).
\step{1}{4} \Assume an algorithm $\mathcal A$ solves $\ATT(n,d(n),(1+\theta)\ln n,\eps)$ in time $O(n^{2-\gamma})$.
Then $\OV_{n,D}$ can be solved in time $O(n^{2-\gamma/2})$.
\pf As in step \sref{1}{6} of the proof of \cref{thm:ldovlb}, with $N_\psi=2^p\le n^{\gamma/8}$ instances and
$R=\lceil18\ln(3\cdot2^p)\rceil$ runs each; that step uses the two implications of its step \sref{1}{5}, which hold here
by \sref{1}{3}, and items (ii) and (iii) of \cref{fact:chen}, which hold here by \cref{lem:magap}(ii) and (iii). The calls take $2^pR\cdot O((n+1)^{2-\gamma})=O(n^{2-7\gamma/8}\log n)$,
and \cref{lem:magap} takes $2^{p+k(\rho+\ell)}nk\poly(D)=n^{1+\gamma/8+o(1)}$, since $c_0<2$ makes
$k(\rho+\ell)=o(\log n)$.
\qedstep{1}{5}
\pf \sref{1}{4} contradicts \sref{1}{1}. Finally $d(n)=n^{o(1)}$ because $(\log n)^{c_0-1}(\log\log n)^2=o(\log n)$ for
$c_0<2$.
\end{steps}
\end{proof}

\subsection{A barrier for the bounded-entry threshold}\label{app:barrier}

The barrier rests on the following tradeoff for Merlin--Arthur protocols, which is Klauck's
argument~\cite[Theorem~1, part~1]{Kla03} with the proof length and the communication kept apart. In a
\emph{public-coin MA protocol} for a function $f$, Merlin sends a proof $z\in\{0,1\}^{c_M}$ to both players, who
then run a public-coin randomized protocol whose transcript has at most $c_P\ge1$ bits and determines the
output. The protocol computes $f$ with error $1/4$ if every input with $f=1$ has a proof accepted with
probability at least $3/4$, and every input with $f=0$ is accepted with probability at most $1/4$ under every
proof. The one-message protocols of \cref{sec:imported} are of this form after Alice announces her decision.

\begin{lemma}[Klauck's tradeoff]\label[lemma]{lem:klauck}
There is an absolute constant $\alpha_0\in(0,1]$ such that every public-coin MA protocol computing
$\DISJ_D$ with error $1/4$ satisfies $(c_M+1)\,c_P\ge\alpha_0D$.
\end{lemma}

\begin{proof}
\begin{steps}
\step{1}{1} \Let $\alpha_1,\eps_1,\mu$ be as in \cref{fact:razborov}, with $\alpha_1\le1$ without loss of
generality, \Let $\mu_1$ and $\mu_0$ be $\mu$ conditioned on $\DISJ_D^{-1}(1)$ and on $\DISJ_D^{-1}(0)$,
and \Let $\eta=\alpha_12^{-c_M}/16$.
\step{1}{2} \Let $t=\lceil8(c_M+\log(16/\alpha_1))\rceil$. Repeating the randomized part $t$ times with fresh
coins and taking the majority gives, for every fixed proof, a protocol with transcripts of at most
$k=tc_P$ bits whose acceptance probability is at least $1-\eta$ when the original one is at least $3/4$, and at
most $\eta$ when the original one is at most $1/4$.
\pf By Hoeffding's inequality, the majority of $t$ independent runs errs with probability at most
$e^{-t/8}\le\eta$, because $t/8\ge c_M\ln2+\ln(16/\alpha_1)$. The $t$ transcripts determine the majority.
\step{1}{3} There are a proof $z^*$ and a set $G\subseteq\DISJ_D^{-1}(1)$ with $\mu_1(G)\ge2^{-c_M}$ such that the
protocol of \sref{1}{2} with proof $z^*$ accepts every input of $G$ with probability at least $1-\eta$.
\pf Assign to every disjoint input a proof accepted with probability at least $3/4$. One of the at most
$2^{c_M}$ proofs receives $\mu_1$-mass at least $2^{-c_M}$.
\step{1}{4} There is a coin string such that the resulting deterministic protocol, with accepting set
$\mathrm{Acc}$, satisfies $\mu_1(G\cap\mathrm{Acc})\ge\mu_1(G)/4$ and
$\mu_0(\mathrm{Acc})\le2\eta\,\mu_1(G\cap\mathrm{Acc})/\mu_1(G)$.
\pf Over the coins, $\mathbb E[\mu_1(G\cap\mathrm{Acc})]\ge(1-\eta)\mu_1(G)$ by \sref{1}{3}, and
$\mathbb E[\mu_0(\mathrm{Acc})]\le\eta$ by \sref{1}{2} and soundness. So
$Y=\mu_1(G\cap\mathrm{Acc})-\frac{\mu_1(G)}{2\eta}\mu_0(\mathrm{Acc})$ has
$\mathbb EY\ge(\frac12-\eta)\mu_1(G)\ge\mu_1(G)/4$, and some coin string has $Y\ge\mu_1(G)/4$. Both claims
follow, as $\mu_0(\mathrm{Acc})\ge0$.
\step{1}{5} $k\ge\eps_1D-c_M-\log(8/\alpha_1)$.
\begin{steps}
\step{2}{1} $\mathrm{Acc}$ is the disjoint union of at most $2^k$ rectangles.
\pf The inputs with a given transcript form a rectangle, and the transcript determines the output.
\step{2}{2} $\frac14\mu_0(\mathrm{Acc})\ge\frac34\alpha_1\,\mu_1(G\cap\mathrm{Acc})-2^{k-\eps_1D}$.
\pf Apply \cref{fact:razborov} to each rectangle of \sref{2}{1} and add, using
$\mu(\cdot\cap\DISJ_D^{-1}(0))=\frac14\mu_0$, $\mu(\cdot\cap\DISJ_D^{-1}(1))=\frac34\mu_1$ and
$\mu_1(\mathrm{Acc})\ge\mu_1(G\cap\mathrm{Acc})$.
\qedstep{2}{3}
\pf By \sref{1}{4}, $\frac14\mu_0(\mathrm{Acc})\le\frac{\eta}{2\mu_1(G)}\mu_1(G\cap\mathrm{Acc})\le
\frac{\alpha_1}{32}\mu_1(G\cap\mathrm{Acc})$, since $\eta\le\alpha_1\mu_1(G)/16$. With \sref{2}{2},
$2^{k-\eps_1D}\ge(\frac34-\frac1{32})\alpha_1\mu_1(G\cap\mathrm{Acc})\ge\frac{\alpha_1}{8}\mu_1(G)\ge
\frac{\alpha_1}{8}2^{-c_M}$.
\end{steps}
\qedstep{1}{6}
\pf \Let $K_1=8\log(16/\alpha_1)+9$ and $K_2=\log(8/\alpha_1)$, so that $k\le(8c_M+K_1)c_P$ and
$(8c_M+K_1)c_P\ge\eps_1D-c_M-K_2$ by \sref{1}{5}. If $c_M\ge\eps_1D/4$, then $(c_M+1)c_P\ge c_M\ge\eps_1D/4$, as
$c_P\ge1$. If $D<4K_2/\eps_1$, then $(c_M+1)c_P\ge1>\eps_1D/(4K_2)$. Otherwise $\eps_1D-c_M-K_2\ge\eps_1D/2$, and
$(c_M+1)c_P\ge(8c_M+K_1)c_P/K_1\ge\eps_1D/(2K_1)$, because $K_1\ge8$. Take
$\alpha_0=\min\{\eps_1/4,\eps_1/(4K_2),\eps_1/(2K_1),1\}$.
\end{steps}
\end{proof}

\thmbarrier*

\begin{proof}
\begin{steps}
\step{1}{1} \Let $Q_2=\max\|q(\mu,a)\|_2$ and $K_2=\max\|k(\mu,b)\|_2$, so that $\sigma=Q_2K_2$. Every logit
$\ip{q(\mu,a)}{k(\mu,b)}$ lies in $[-\sigma,\sigma]$, and $\Delta\le2\sigma$; in particular $\sigma>0$ and
$\Gamma\ge1/2$.
\pf $|\ip qk|\le\|q\|_2\|k\|_2\le\sigma$. With $e_1$ the first unit vector, (G1) for the disjoint pair
$(e_1,0)$ gives $\mu$ with $\ip{q(\mu,e_1)}{k(\mu,0)}\ge h(\mu,e_1)$, and (G2) for the intersecting pair
$(e_1,e_1)$ gives $\ip{q(\mu,e_1)}{k(\mu,e_1)}\le h(\mu,e_1)-\Delta$ for the same $\mu$. Two logits in
$[-\sigma,\sigma]$ differ by at least $\Delta$.
\step{1}{2} \Let $u=\lceil384\,\Gamma^2\rceil$, $t_0=\sqrt{2\ln(32u)}$ and $\ell_0=\lceil\log(8t_0^2\Gamma)\rceil$. \Let the MA
protocol for $\DISJ_D$ on inputs $a,b$ be: Merlin sends $\mu$; public coins pick independent uniform
$s_1,\dots,s_u\in\{-1,1\}^d$; for each $i$ Bob sends the integer $\hat k_i$ nearest to $2^{\ell_0}Y_i/(t_0K_2)$, where $Y_i$ is
$\ip{s_i}{k(\mu,b)}$ clamped to $[-t_0K_2,t_0K_2]$; Alice computes
$Z=\frac1u\sum_i\ip{s_i}{q(\mu,a)}\,t_0K_22^{-\ell_0}\hat k_i$ and sends $1$ if and only if $Z\ge h(\mu,a)-\Delta/2$. It
computes $\DISJ_D$ with error $1/4$, with $c_M=p$ and $c_P\le3885\,\Gamma^2\log(2+\Gamma)$.
\begin{steps}
\step{2}{1} \Let $q=q(\mu,a)$, $k=k(\mu,b)$ and $X_i=\ip{s_i}q\ip{s_i}k$. The $X_i$ are independent, have mean $\ip qk$,
and satisfy $\mathbb EX_i^2\le3\sigma^2$.
\pf $\mathbb E[s_is_i^\top]$ is the identity, which gives the mean. For uniform $s\in\{-1,1\}^d$ and $x\in\R^d$,
$\mathbb E\ip sx^4=3\|x\|_2^4-2\sum_tx_t^4\le3\|x\|_2^4$, so by the Cauchy--Schwarz inequality
$\mathbb EX_i^2\le(\mathbb E\ip{s_i}q^4\,\mathbb E\ip{s_i}k^4)^{1/2}\le3\|q\|_2^2\|k\|_2^2\le3\sigma^2$.
\step{2}{2} With probability at least $3/4$, $\bigl|\frac1u\sum_iX_i-\ip qk\bigr|<\Delta/4$, and
$|\ip{s_i}q|\le t_0Q_2$ and $|\ip{s_i}k|\le t_0K_2$ for all $i$.
\pf By Chebyshev's inequality and \sref{2}{1}, the first condition fails with probability at most
$3\sigma^2/(u(\Delta/4)^2)=48\Gamma^2/u\le1/8$. By Hoeffding's inequality, $\Pr[|\ip sx|>t_0\|x\|_2]\le2e^{-t_0^2/2}=1/(16u)$
for each of the $2u$ sums, and a union bound gives $1/8$.
\step{2}{3} On the event of \sref{2}{2}, $|Z-\ip qk|<\Delta/2$.
\pf No clamping occurs. So the $i$th term of $Z$ differs from $X_i$ by at most
\[
|\ip{s_i}q|\cdot t_0K_2\,2^{-\ell_0-1}\le t_0^2\sigma\,2^{-\ell_0-1}\le\Delta/16,
\]
because $2^{\ell_0}\ge8t_0^2\Gamma$ and $\sigma/\Gamma=\Delta$. Hence $|Z-\ip qk|<\Delta/4+\Delta/16$.
\step{2}{4} Completeness and soundness hold with error $1/4$.
\pf If $\ip ab=0$, (G1) gives $\mu$ with $\ip qk\ge h(\mu,a)$, and by \sref{2}{2} and \sref{2}{3} Alice accepts with
probability at least $3/4$. If $\ip ab\ge1$, every $\mu$ has $\ip qk\le h(\mu,a)-\Delta$ by (G2), and Alice accepts
with probability at most $1/4$. Alice knows $h(\mu,a)$, $\Delta$, $t_0$, $\ell_0$ and $K_2$.
\step{2}{5} $c_P\le3885\,\Gamma^2\log(2+\Gamma)$.
\pf Each $\hat k_i$ is an integer in $[-2^{\ell_0},2^{\ell_0}]$ and takes at most $\ell_0+2\le\log(64t_0^2\Gamma)$ bits, and
$c_P\le u(\ell_0+2)+1$. As $\Gamma\ge1/2$, $u\le388\Gamma^2$ and $t_0^2\le2\ln(12416\Gamma^2)$, so
$64t_0^2\Gamma\le256\Gamma\ln(112\Gamma)\le(103\Gamma)^2$, using $\ln y\le y/e$. Hence
$c_P\le776\Gamma^2\log(103\Gamma)+1\le777\Gamma^2\log(103\Gamma)$, as $\Gamma^2\log(103\Gamma)\ge1$. Finally
$\log(103\Gamma)\le5\log(2+\Gamma)$, because $(2+\Gamma)^5/\Gamma$ is smallest at $\Gamma=1/2$, where it exceeds $103$.
\end{steps}
\step{1}{3} $c_P\ge\alpha_0D/(p+1)$.
\pf By \cref{lem:klauck} with $c_M=p$.
\qedstep{1}{4}
\pf By \sref{1}{2} and \sref{1}{3}, $3885\Gamma^2\log(2+\Gamma)\ge\alpha_0D/(p+1)$. Take $\alpha_2=\alpha_0/3885$.
\end{steps}
\end{proof}

\end{document}